\documentclass[11pt]{article}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\usepackage[colorlinks=true,allcolors=blue!45!black]{hyperref}
\newcommand{\paperTitle}{Optimal Stopping from Expected Maxima}
\newcommand{\paperAuthor}{Dimitris Moustakas}
\hypersetup{pdftitle={\paperTitle},pdfauthor={\paperAuthor},
  pdfsubject={Information and sharp guarantees in i.i.d. optimal stopping},
  bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{athm}{Theorem}[section]
\newtheorem{aprop}[athm]{Proposition}
\newtheorem{acor}[athm]{Corollary}
\begin{document}
\begin{center}
  {\LARGE\bfseries \paperTitle\par}
  \medskip{\large \paperAuthor\par}
\end{center}

\begin{abstract}
A gambler sees $n$ i.i.d.\ nonnegative offers in sequence and may accept
one. He knows only the expected maxima $\mu_j$ of $j$ draws for
$j$ in a nonempty set $J_n\subseteq\{1,\ldots,n\}$. Put $S_n=\sum_{j\in J_n}j/n$.
He can match the optimal expected reward of a gambler who knows the law
to within $o(\mu_n)$ uniformly over laws if and only if $S_n\to\infty$.
Deterministic thresholds limit the loss to $O(\mu_n/\sqrt{S_n})$.
If $S_n$ stays bounded, there are two absolutely continuous laws of
bounded support with identical reports. Every randomized adaptive rule
loses a fixed fraction of $\mu_n$ on one of them.

For noisy reports at horizons proportional to $n$, we characterize
recovery by the number of well-separated horizons at each precision
scale. With $\mu_n$ exact and errors at most $\mu_n/n$ elsewhere,
$\lfloor\sqrt n\rfloor$ reports spread evenly over the last half suffice.
The same number of consecutive reports ending at $n$ leave a fixed loss.

The first $m$ exact reports alone permit uniform recovery if and only if
$m/\sqrt n\to\infty$. For every sufficiently small fixed $\varepsilon>0$,
$\Theta_\varepsilon(\sqrt n)$ such reports are necessary and sufficient
to earn a $\Gamma_\star-\varepsilon$ share of the expected maximum, where
$\Gamma_\star$ is the sharp i.i.d.\ prophet ratio.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $n=2^k$ with $k\ge3$. A gambler sees $n$ independent offers from the same law,
one at a time, and may stop to accept the current offer. Write $\mu_j$
for the expected maximum of $j$ offers. Which list lets him play nearly
as well as a gambler who knows the law?
\[
  \mu_n,\mu_{n/2},\ldots,\mu_2,\mu_1
  \qquad\text{or}\qquad
  \mu_{n-1},\mu_{n-2},\ldots,\mu_{n-k-1}.
\]
Both lists contain $k+1$ numbers. With the first, every rule loses at
least $\varepsilon\mu_n$ in expectation on some law, for an absolute
$\varepsilon>0$ and all large $k$. With the second, the gambler can reduce
the loss to $O(\mu_n/\sqrt k)$ uniformly over laws, even though the list
omits $\mu_n$.

Let $F$ be a law on $[0,\infty)$ with finite positive mean. For independent
draws $X_1,X_2,\ldots$ from $F$, write $M_j=\max_{i\le j}X_i$ and
$\mu_j(F)=\mathbb E_F M_j$. A prophet sees all $n$ offers and takes $M_n$.
An informed gambler knows $F$ and compares each offer with the optimal
expected reward $V_j(F)$ from the $j$ remaining draws. Thus
$V_0(F)=0$ and $V_{j+1}(F)=\mathbb E_F\max\{X_1,V_j(F)\}$.

Our gambler knows $n$, a prescribed nonempty set $J\subseteq\{1,\ldots,n\}$,
and the reports $(\mu_j(F))_{j\in J}$. His stopping rule $A$ may use a
private random seed and every offer seen so far. If he declines them all,
we set $\tau_A=n+1$ and $X_{\tau_A}=0$ by convention. Write
\[
  \mathcal R_n(J)=\inf_A\sup_F
    \frac{V_n(F)-\mathbb E_F X_{\tau_A}}{\mu_n(F)},\qquad
  S_n(J)=\sum_{j\in J}\frac jn .
\]
The reports allow \emph{uniform recovery} if the normalized minimax regret
$\mathcal R_n(J_n)$ tends to zero.

\begin{theorem}[Exact reports]\label{th:main}
For every sequence of nonempty report sets $J_n\subseteq\{1,\ldots,n\}$,
\[
  \mathcal R_n(J_n)\longrightarrow0
  \quad\Longleftrightarrow\quad S_n(J_n)\longrightarrow\infty .
\]
Deterministic thresholds give $\mathcal R_n(J)\le C/\sqrt{S_n(J)}$ for
an absolute $C$. For each $B\ge1$ there are $\varepsilon_B>0$ and $N_B$
such that whenever $n\ge N_B$ and $S_n(J)\le B$, two bounded, absolutely
continuous laws with $\mu_n=1$ give identical reports, yet every randomized
adaptive rule has regret at least $\varepsilon_B$ on one of them, even if
the gambler knows both candidates.
\end{theorem}

The dyadic list has $S_n=2-1/n$, whereas the second list has
$S_n=(k+1)(1-(k+2)/(2n))$. For the first $m$ horizons the sum is
$m(m+1)/(2n)$. For $J\subseteq[an,n]$ we have $a|J|\le S_n(J)\le|J|$.

\begin{corollary}[Short prefixes and long horizons]\label{cor:prefix}
Given $\mu_1,\ldots,\mu_m$ alone, the normalized regret is $O(\sqrt n/m)$
and uniform recovery holds if and only if $m/\sqrt n\to\infty$. The same
holds if $\mu_n$ is also given. When $J_n\subseteq[an,n]$ for fixed $a>0$,
the normalized regret is $O_a(|J_n|^{-1/2})$ and uniform recovery holds
if and only if $|J_n|\to\infty$.
\end{corollary}

\paragraph{From reports to decisions.}
The proof represents $\mu_j$ as the value at $s=j/n$ of a holomorphic
function. The difference of two compatible functions vanishes at every
reported fraction. Dividing by the corresponding finite Blaschke product
controls the difference at other horizons, including the missing full
horizon. The gambler works backward using the smallest one-step gain
compatible with the reports. We approximate an upper quantile cutoff
by a polynomial in an exponential of the offer's rank. The profile then
determines the expected payment of the approximate rule. The error bound
grows with the probability of acceptance, which also reduces the effect
of earlier errors in the backward recursion.

For the converse, two laws with identical reports could still have the
same optimal decisions, or the gambler could learn which law he faces
from the first few draws. We multiply a Laplace transform by the same
Blaschke product to construct a perturbation of an offer quantile. The
resulting laws differ by $O_B(1/n)$ in total variation on a single draw,
yet their informed continuation values stay separated over an interval
of dates. With probability bounded away from zero the coupled sequences
agree through a string of low offers followed by one offer strictly
between those continuation values.

\paragraph{Precision and placement.}
Suppose $\mu_n$ is exact and the other reports have error at most
$\delta_n\mu_n$. For horizons in $[an,n]$ with fixed $a>0$, recovery is
possible precisely when, for every fixed integer $k\ge1$, one can select
a growing number of reported fractions at pairwise distances greater
than $\delta_n^{1/k}$ (Theorem~\ref{th:noise}). For example, take
$\lfloor\sqrt n\rfloor$ reports including $\mu_n$ and set $\delta_n=1/n$.
Spreading them evenly over the last half of the horizon suffices for
recovery. Taking consecutive horizons ending at $n$ leaves a fixed loss.

\paragraph{The prophet ratio.}
A different benchmark is the gambler's worst-case share of the prophet's reward,
\[
  \mathcal P_n(J)=\sup_A\inf_F\frac{\mathbb E_F X_{\tau_A}}{\mu_n(F)} .
\]
Hill and Kertz determine the informed i.i.d.\ ratio for each horizon
\cite{HK}. Kertz identifies its limit $\Gamma_\star=0.74544\ldots$ \cite{Kertz},
and Correa et al.\ give threshold rules attaining this limiting guarantee at
every horizon \cite{Correa}. Feng, Jin, Wu and Xiang give a $0.7419$ guarantee
from $\mu_n$ alone and a strict upper bound below $\Gamma_\star$ for adaptive
rules with this information \cite[Theorems~1.1 and~C.2]{Feng}.
Their upper bound uses two candidate laws and an extremal Poisson process.
We preserve a strict gap while matching multiple expected maxima, even
when the reported fractions approach each other. In particular, adding
the half-horizon mean still leaves a gap. For $J_n\subseteq[an,n]$,
$\mathcal P_n(J_n)\to\Gamma_\star$ if and only if $|J_n|\to\infty$
(Corollary~\ref{cor:longprophet}).

The distinction between the two benchmarks matters for short prefixes.
To recover $V_n(F)$ uniformly from $\mu_1,\ldots,\mu_m$ we need
$m/\sqrt n\to\infty$. To approach the sharp prophet ratio to a fixed
accuracy, a constant multiple of $\sqrt n$ suffices. More precisely,
$O(\sqrt n/\varepsilon)$ initial reports give $\Gamma_\star-\varepsilon$
for fixed $\varepsilon>0$ and large $n$. A sufficiently small multiple of $\sqrt n$
leaves a fixed gap even with $\mu_n$ given (Corollary~\ref{cor:fixed}).
Every sequence of laws approaching the sharp informed ratio has the
same limiting profile
of expected maxima (Proposition~\ref{prop:profile}). If the first
$\lfloor C\sqrt n\rfloor$ reports are compatible with such a sequence,
the gambler recovers the informed value for every fixed $C>0$
(Proposition~\ref{prop:critical}). Whether $C=1$ suffices for the sharp
ratio uniformly over laws remains open.

\paragraph{Related work.}
Correa, Dütting, Fischer and Schewior show that with $o(n)$ additional
samples from an unknown i.i.d.\ law the asymptotic prophet ratio is at
most $1/e$ \cite{CDFS}. Li, Wu and Wu study access to quantiles of that
law \cite{LWW}. Correa, Cristi, Livanos, Verdugo and Zhang show that in
the general independent setting even all ordinary moments of each offer
yield a worst-case ratio of order $1/\log n$ \cite{CCLVZ}. Expected maxima
are linear functionals of the quantile of a common law. Their dependence
on the sample size lets us ask which choices of horizons determine the
decisions needed for a given stopping problem.

Hill and Spruill show that an integrable law is determined by its expected
maxima at any infinite set of integer horizons $J$ with $\sum_{j\in J}1/j=\infty$
\cite{HillSpruill}. Papadatos characterizes sequences of expected maxima in terms
of Bernstein functions \cite{Papadatos}. In our problem $F$ and $J_n$ can both
vary with $n$. The relevant exponents are $a=j/n$. For $0<a\le1$ the quantity
$a/(1+a^2)$ in the full Müntz theorem lies between $a/2$ and $a$
\cite{BorweinErdelyi}. For consecutive integer powers, Newman and Rivlin obtain
the same square-root scale in approximating a high power by lower-degree
polynomials \cite{NewmanRivlin}.

\section{Proof of the exact-report criterion}\label{sec:exact}

\subsection{The expected maximum as a function of the horizon}\label{sec:profile}

Write $G=F^n$ for the cdf of the maximum of $n$ draws. Let $\lambda_F$ be
the image of $(1-G(x))\,dx$ on $[0,\infty)$ under $x\mapsto G(x)$. Its
total mass is $\mu_n(F)$. For a finite positive measure $\lambda$ on
$[0,1]$, write $\|\lambda\|$ for its mass and define its profile by
\[
 P_\lambda(s)=\int K_s(u)\,\lambda(du),\qquad
 K_s(u)=\frac{1-u^s}{1-u},\qquad K_s(0)=1,\quad K_s(1)=s\quad(s>0).
\]
In particular $P_\lambda(1)=\|\lambda\|$. The tail formula
$\mu_j=\int_0^\infty(1-G(x)^{j/n})\,dx$ gives
$\mu_j=P_{\lambda_F}(j/n)$. Thus the reports specify a set of measures
\[
 \Lambda_n=\{\lambda\ge0:P_\lambda(j/n)=\mu_j\text{ for every }j\in J\}
\]
containing $\lambda_F$. For $0<s\le1$ we have $s\le K_s\le1$ by concavity
of $u^s$ and $u^s\ge u$. Any one report bounds the masses in $\Lambda_n$,
so this set is weakly compact. The graph of the correspondence from
reports to measures is closed since $K_s$ is continuous on $[0,1]$.

\begin{lemma}[Zeros of compatible profiles]\label{lem:product}
For $\lambda,\lambda'\in\Lambda_n$, set $M=\max(\|\lambda\|,\|\lambda'\|)$.
For every $s>0$,
\begin{equation}\label{eq:product}
 |P_\lambda(s)-P_{\lambda'}(s)|
 \le 8M(1+s)\prod_{j\in J}\left|\frac{s-j/n}{s+j/n}\right|.
\end{equation}
\end{lemma}

\begin{proof}
For $\operatorname{Re}s>0$, the kernel $K_s(u)$ is holomorphic in $s$. Its
modulus is at most $4$ for $u\le1/2$. For $u>1/2$ the identity
$1-u^s=s\int_u^1 t^{s-1}dt$ gives $|K_s(u)|\le2|s|$. Thus
$(P_\lambda-P_{\lambda'})(s)/(1+s)$ is holomorphic and bounded by $8M$ in the
right half-plane. It vanishes at each $a=j/n$. The map $s\mapsto(s-a)/(s+a)$
takes this half-plane to the unit disk and $a$ to zero. By the Schwarz lemma,
dividing out the factor $(s-a)/(s+a)$ preserves the bound. Dividing once at
each reported horizon gives \eqref{eq:product}.
\end{proof}

Write $S=S_n(J)$. Since $|(s-a)/(s+a)|\le e^{-2\min(s/a,a/s)}$ and
$0<a\le1$, the product is at most $\exp[-2S\min(s,1/s)]$. At $s=1$ this gives
\begin{equation}\label{eq:scale}
 \big|\|\lambda\|-\|\lambda'\|\big|\le 16M e^{-2S}.
\end{equation}
Thus even if $n\notin J$, all compatible full-horizon means agree up to
an exponentially small relative error as $S$ grows.

\subsection{Thresholds from the reported means}\label{sec:certificate}

The gambler works backward, crediting each extra draw with the smallest
gain compatible with his reports. We first specify the rule in the units
of the observed offers. For $0<u<1$ and $t>0$ put
\[
 Q_\lambda(u)=\int_{[0,u]}\frac{\lambda(dv)}{1-v},\qquad
 q_\lambda(t)=Q_\lambda(e^{-t}),\qquad h_\lambda=\lambda(\{1\}).
\]
The term $h_\lambda$ accounts for the contribution of arbitrarily rare,
large offers in weak limits of the measures.
For the actual law, $h_{\lambda_F}=0$ and $Q_{\lambda_F}(u)$ is the length
of $\{x\ge0:G(x)\le u\}$. Thus $Q_{\lambda_F}(U)$ has cdf $G$ for uniform
$U$ on $(0,1)$. For $T$ exponential of rate $1/n$, the variable $e^{-T}$
has cdf $u^{1/n}$ on $[0,1]$. Thus $q_{\lambda_F}(T)$ has cdf
$G^{1/n}=F$. We call $T$ the rank of the offer, with smaller ranks giving
larger offers. Tonelli's theorem gives, for every $\lambda$,
\begin{equation}\label{eq:ranktransform}
 \frac{P_\lambda(s)}s=h_\lambda+\int_0^\infty q_\lambda(t)e^{-st}\,dt .
\end{equation}
Define the gain and the thresholds by
\begin{align}
 D_n(\lambda,x)&=h_\lambda+\int_0^\infty(q_\lambda(t)-x)_+e^{-t/n}\,dt,
 \label{eq:gain}\\
 w_0&=0,\qquad
 w_{j+1}=w_j+\frac1n\min_{\lambda\in\Lambda_n}D_n(\lambda,w_j).
 \label{eq:rule}
\end{align}
With $j$ further draws, accept the current offer if it is at least $w_j$.
The minimizing measure may change at each step. Only the reports enter
the recursion, and the gambler need never observe a rank.
Since $D_n(\lambda_F,x)=n\mathbb E_F(X_1-x)_+$, a continuation paying
at least $w_j$ in expectation gives a reward of at least
$\mathbb E_F\max(X_1,w_j)\ge w_{j+1}$ with one more draw. By induction
the rule earns at least $w_n$ and $0\le w_j\le V_j(F)$ for every $j$.

For fixed $n$, $D_n$ is continuous in $(\lambda,x)$. Indeed, it equals
\[
 nP_\lambda(1/n)-\int_0^\infty\min(q_\lambda(t),x)e^{-t/n}\,dt .
\]
Under weak convergence the quantiles converge at every $t>0$ for which
the limiting measure has no atom at $e^{-t}$, so dominated convergence
applies. The closed graph and the locally uniform mass bound on $\Lambda_n$
make the minimum in \eqref{eq:rule} lower semicontinuous in the reports
and $x$ on the feasible domain, by subsequence extraction. Hence the
thresholds are Borel functions. The same argument applies to the compact
sets of measures for noisy reports in Section~\ref{sec:precision}.

Scaling the reports scales the measures, the thresholds and the reward
by the same factor. In the analysis we may therefore take $\mu_n(F)=1$
even when the gambler does not know this number. For an integer $r\ge8$ let
\[
 \Delta_r(\Lambda_n)=
 \sup_{\lambda,\lambda'\in\Lambda_n}\ \sup_{1/r\le s\le4r}
 |P_\lambda(s)-P_{\lambda'}(s)|.
\]
We will show that the regret of \eqref{eq:rule} is at most
$C/r+e^{Cr}\Delta_r(\Lambda_n)$ for $n\ge r^2$.
The key is to approximate a decision of the form $T\le T_0$ by a polynomial
in an exponential of the rank. Each monomial then has a known integral
up to the profile error, by \eqref{eq:ranktransform}.

\subsection{Approximating a rank cutoff}\label{sec:cutoff}

\begin{lemma}\label{lem:poly}
Let $q\ge0$ be nonincreasing with $\int_0^\infty q(t)e^{-t}\,dt=1$.
Fix an integer $r\ge8$, a cutoff $0\le T\le r^2/16$ and $A=1+T$.
There is a polynomial $p$ taking values in $[0,1]$ on $[0,1]$, with
monomial degrees in $[r/8,3r]$, such that
\begin{equation}\label{eq:cutoff}
 \int_0^T q(t)\bigl(1-p(e^{-t/A})\bigr)\,dt
 +\int_T^\infty p(e^{-t/A})\,dt\le C A/r
\end{equation}
for an absolute constant $C$.
\end{lemma}

\begin{proof}
Put $u=e^{-T/A}\ge e^{-1}$. We smooth the step at $u-1/r$ in the angular
coordinate $y=(1+\cos\theta)/2$. The shift protects the contribution of
very large offers near $t=0$, where $q$ need not be bounded.
Let $Z$ have density on $[-\pi,\pi]$ proportional to
$(\sin(rz/2)/\sin(z/2))^4$. This Jackson kernel \cite{Temlyakov} is an
even trigonometric polynomial of degree $2(r-1)$. Before normalization
it is bounded by $C\min(r^4,|z|^{-4})$ and is at least $c r^4$ for
$|z|\le 1/r$. Splitting the second moment integral at $|z|=1/r$ gives
$\mathbb E Z^2\le C/r^2$. Define
\[
 P(y)=\mathbb P\left\{\frac{1+\cos(\theta+Z)}2\ge u-\frac1r\right\},
 \qquad B(y)=\mathbb P\{\operatorname{Bin}(r,y)\ge r/8\},\qquad p=BP.
\]
Convolution with the kernel gives an even trigonometric polynomial in
$\theta$, hence a polynomial $P$ in $y$ of degree at most $2(r-1)$.
The binomial factor removes all powers below $\lceil r/8\rceil$.
By Markov's inequality $B(y)\le8y$, and by Chebyshev's inequality
$1-B(y)\le C/r$ for $y\ge u$.

For $y<u$, the change in the cosine coordinate is at most $|Z|/2$.
Integrating the resulting bound on the length of the interval where
the step can be one gives
\[
 \int_T^\infty p(e^{-t/A})\,dt
 = A\int_0^u B(y)P(y)\frac{dy}{y}
 \le 8A\left(\frac1r+\frac12\mathbb E|Z|\right)\le CA/r .
\]
For $y\ge u$, put $d=y-u+1/r$. Taylor's theorem bounds the change in
the coordinate by $\sqrt{1-y}\,|Z|+Z^2/4$. For the step to be zero one
of these terms must exceed $d/2$. Consequently
\[
 1-P(y)\le \frac C{r^2}\left(\frac{1-y}{d^2}+\frac1d\right).
\]
Since $q(t)(1-e^{-t})\le1$ and $A\ge1$, we have
$q(t)(1-e^{-t/A})\le1$. Also $\int_0^T q(t)\,dt\le CA$ by splitting
the integral at $1$. Thus the $1/d$ term and $1-B$ together cost at most
$CA/r$. The remaining term costs at most
\[
 \frac{CA}{r^2}\int_u^1\frac{dy}{y(y-u+1/r)^2}\le CA/r .
\]
This proves \eqref{eq:cutoff}.
\end{proof}

\subsection{A quantitative bound on the stopping loss}

\begin{lemma}[Recovery from compatible measures]\label{lem:recovery}
Let $\mu_n(F)=1$ and let $\Lambda_n$ be any weakly compact set of finite
positive measures containing $\lambda_F$. For every integer $r\ge8$ with
$r^2\le n$, the recursion \eqref{eq:rule} satisfies
\begin{equation}\label{eq:recovery}
  V_n(F)-w_n\le C/r+e^{Cr}\Delta_r(\Lambda_n)
\end{equation}
with an absolute constant $C$.
\end{lemma}

\begin{proof}
Write $q=q_{\lambda_F}$ and $K=r^2/16$. For $0\le T\le K$ take $A$ and
$p(y)=\sum_k c_k y^k$ from Lemma~\ref{lem:poly}. For every $\lambda\in\Lambda_n$,
\begin{equation}\label{eq:polyprofile}
 h_\lambda p(1)+\int_0^\infty q_\lambda(t)e^{-t/n}p(e^{-t/A})\,dt
 =\sum_k c_k\,\frac{P_\lambda(s_k)}{s_k},\qquad s_k=\frac1n+\frac kA .
\end{equation}
Here $1/r\le s_k\le4r$ since $1\le A\le r^2/8$ and $r/8\le k\le3r$.
Also $\sum_k|c_k|\le e^{Cr}$. Indeed, the expansion of $p$ in shifted
Chebyshev polynomials $T_j(2y-1)$ has coefficients bounded by two by cosine
orthogonality. The sums of absolute monomial coefficients of these basis
polynomials are at most $7^j$ by the three-term recurrence.

It follows that \eqref{eq:polyprofile} differs from its value for $\lambda_F$
by at most $E=e^{C_0r}\Delta_r(\Lambda_n)$ for an absolute $C_0$.
Since $0\le p\le1$, we can lower bound \eqref{eq:gain} by weighting
$q_\lambda(t)-x$ by $p(e^{-t/A})$ and replacing $h_\lambda$ by
$h_\lambda p(1)$. Applying \eqref{eq:polyprofile} and then \eqref{eq:cutoff}
gives, for $0\le x\le1$,
\begin{equation}\label{eq:onegain}
 \min_{\lambda\in\Lambda_n}D_n(\lambda,x)
 \ge \int_0^T(q(t)-x)e^{-t/n}\,dt-\frac{C(1+T)}r-E.
\end{equation}
Indeed, below $T$ any loss in the integral is bounded by the missed
offer value, and above $T$ it is bounded by $x$ times the extra weight.

A large cutoff increases the error in \eqref{eq:onegain}, but it also
reduces the probability of continuing. To use this fact, first take
$L=\lceil n/r\rceil$ steps of \eqref{eq:rule}. Since $q(t)\ge q(K)$ for
$t\le K$, applying \eqref{eq:onegain} at $T=K$ gives
\[
 w_{j+1}\ge e^{-K/n}w_j+(1-e^{-K/n})q(K)
             -\frac{C(1+K)}{nr}-\frac En .
\]
Summing the geometric series and using $q(K)\le(1-e^{-K})^{-1}$ gives
\[
 q(K)-w_L\le q(K)e^{-KL/n}
      +\frac{C(1+K)/r+E}{n(1-e^{-K/n})}\le C/r+CE .
\]

Start the informed recursion at $v_0=q(K)$ and put
$v_{j+1}=\mathbb E_F\max(X_1,v_j)$. Since $v_j\ge q(K)$, the set
$\{t:q(t)>v_j\}$ is an initial interval of length $T_j\le K$.
Use \eqref{eq:onegain} with $x=w_{L+j}$ and $T=T_j$. Subtracting from
the informed update gives, for $b_j=v_j-w_{L+j}$,
\[
 b_{j+1}\le e^{-T_j/n}b_j+\frac{C(1+T_j)}{nr}+\frac En.
\]
Since $T_j\le n$, we have $1-e^{-T_j/n}\ge T_j/(2n)$. Hence
\[
 e^{-T_j/n}b_j+\frac{CT_j}{nr}
 \le e^{-T_j/n}b_j+(1-e^{-T_j/n})\frac{2C}{r}
 \le\max\{b_j,2C/r\}.
\]
By induction
$b_j\le\max(b_0,2C/r)+j(C/r+E)/n$.
Finally $v_{n-L}\ge V_{n-L}(F)\ge(1-L/n)V_n(F)$ since the increments
of the informed value decrease. Using $V_n(F)\le1$ and increasing $C$
gives \eqref{eq:recovery}.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{th:main}]
Normalize $\mu_n(F)=1$ for the analysis. For $S=S_n(J)$ sufficiently large,
\eqref{eq:scale} applied with $\lambda'=\lambda_F$ bounds all compatible
masses by two. By \eqref{eq:product},
$\Delta_r(\Lambda_n)\le16(1+4r)\exp[-S/(2r)]$.
Taking $r=\lfloor c\sqrt S\rfloor$ with $c>0$ sufficiently small makes
the second term in \eqref{eq:recovery} at most $1/r$ for all large $S$.
We have $r^2\le n$ since $S\le(n+1)/2$. For bounded $S$ the trivial regret
bound of one suffices after increasing the absolute constant.
\end{proof}

\subsection{Two laws with the same reported means}\label{sec:perturb}

For the lower bound we may give the gambler $\mu_n$ as an extra report
whenever $n\notin J$. This increases $S_n(J)$ by at most one. It therefore
suffices to prove the bound for $n\in J$ and every fixed $B\ge1$.
Write $\mathcal A=\{j/n:j\in J\}$, with $\sum_{a\in\mathcal A}a\le B$.
Let $T$ be exponential of rate $1/n$ and take $q(T)$ as an offer, where $q$ is
decreasing. The largest of $j$ offers is $q$ evaluated at the smallest of $j$
independent copies of $T$, an exponential variable of rate $j/n$. Hence
\begin{equation}\label{eq:laplace}
\mu_j=s\int_0^\infty q(t)e^{-st}\,dt,\qquad s=j/n .
\end{equation}
A perturbation of $q$ preserves the reports if its Laplace transform vanishes
on $\mathcal A$. We need such a perturbation that stays nonzero as $n$ grows
and changes the density of small offers by very little.

\begin{lemma}[A quantile perturbation]\label{lem:perturb}
There is a real $C^2$ function $g$ supported on $[4,\infty)$ with Laplace transform
\begin{equation}\label{eq:perturb}
L_{\mathcal A}(s)=e^{-4s}\frac{s^{12}}{(1+s)^{16}}
                     \prod_{a\in\mathcal A}\frac{s-a}{s+a}.
\end{equation}
For $p=0,1,2$ and $t\ge0$, $|g^{(p)}(t)|\le C_B(1+t)^{-6}$. Moreover,
$L_{\mathcal A}(2)\ge e^{-8-2B}\,2^{12}/3^{16}$.
\end{lemma}

\begin{proof}
The rational factor in \eqref{eq:perturb} is strictly proper and has only negative
real poles. Partial fractions give an inverse supported on $[0,\infty)$, which
$e^{-4s}$ translates by four. On the imaginary axis each factor
$b_a(s)=(s-a)/(s+a)$ has modulus one and satisfies
\[
 |\partial_\omega^\ell b_a(i\omega)|\le 2\ell!\,a\,|\omega|^{-\ell-1}
 \qquad(\ell\ge1,\ \omega\ne0).
\]
In the $k$th derivative of the product, terms differentiating $r$ distinct
factors have total modulus at most $C_k B^r|\omega|^{-k-r}$ by $\sum a\le B$.
For $k\le6$ this bounds the derivative by
$O_B(\max(1,|\omega|^{-2k}))$. The zero of order twelve in the prefactor
absorbs these powers at the origin, also when some derivatives fall on $s^{12}$.
At infinity the rational prefactor is $O(|\omega|^{-4})$. For $p\le2$ this
gives uniform $L^1(\mathbb R)$ bounds on $(i\omega)^p L_{\mathcal A}(i\omega)$
and its first six derivatives. Fourier inversion and six integrations by parts
give the asserted regularity and decay. The lower bound at $2$ follows by summing
$\log[(2+a)/(2-a)]=\int_{-a}^a(2+x)^{-1}dx\le2a$.
\end{proof}

Take $q_0(t)=(1+t)^{-2}$ and $q_{1,n}=q_0+\kappa g_n$, with $g_n$ from
Lemma~\ref{lem:perturb}. Choose $\kappa>0$ depending only on $B$ so that
$|\kappa g_n|\le q_0/2$ and $|\kappa g_n'|\le|q_0'|/2$. Both quantiles decrease
strictly from one to zero, agree on $[0,4]$, and give bounded absolutely
continuous laws. Equations \eqref{eq:laplace} and \eqref{eq:perturb} give
identical reports. In particular their common full-horizon mean is
$M=\int_0^\infty q_0(t)e^{-t}\,dt$, independently of $n$ and $J$.

Along any sequence with $S_n(J_n)\le B$, the derivative bounds give a
subsequence with $g_n\to g$ locally in $C^1$ by Arzelà--Ascoli and in $L^1$ by
the uniform tail bound. Since $\int e^{-2t}g(t)\,dt>0$, the limiting quantile
$q_1=q_0+\kappa g$ differs from $q_0$ somewhere on $(4,\infty)$. It satisfies
the same derivative bounds as $q_{1,n}$.

\subsection{The cost of a common decision}\label{sec:conflict}

Let $F_{0,n},F_{1,n}$ be the two offer laws and let $\nu_n$ have density equal
to the minimum of their densities. For every closed interval $I$ of positive
length inside $(0,1)$, we claim that
\begin{equation}\label{eq:overlap}
\nu_n([0,1])\ge 1-K_B/n,\qquad
\nu_n(I)\ge c_{I,B}/n
\end{equation}
with $c_{I,B}>0$. Use $x=q_0(t)$ as a common coordinate and set
$\phi_n=q_{1,n}^{-1}\circ q_0$. The two densities in $t$ are
$n^{-1}e^{-t/n}$ and $n^{-1}e^{-\phi_n(t)/n}\phi_n'(t)$.

Since $q_0/2\le q_{1,n}\le3q_0/2$, we have $1+\phi_n(t)\asymp 1+t$. The
mean value theorem applied to
$q_0(t)-q_0(\phi_n(t))=\kappa g_n(\phi_n(t))$ gives
$|\phi_n(t)-t|\le C_B(1+t)^{-3}$. Now
$\phi_n'(t)=q_0'(t)/q_{1,n}'(\phi_n(t))$. Using
$|q_0''(y)|=6(1+y)^{-4}$ and $|g_n'(y)|\le C_B(1+y)^{-6}$ gives
$|\phi_n'(t)-1|\le C_B(1+t)^{-3}$. The ratio of derivatives is also bounded
away from zero.

Integrating the difference of the densities gives $O_B(1/n)$. Indeed,
$\int|\phi_n'-1|$ is bounded, and
$|e^{-\phi_n(t)/n}-e^{-t/n}|\le(C_B/n)e^{C_B/n}e^{-t/n}$.
On the compact $t$-interval corresponding to $I$, each density is bounded
below by a positive constant times $1/n$. This proves \eqref{eq:overlap}.
For each $0<\ell<1$ we also have
$\nu_n([0,\ell])\ge1-K_{B,\ell}/n$, since
$F_{0,n}((\ell,1])\le q_0^{-1}(\ell)/n$.

On the convergent subsequence, write $q_{0,n}=q_0$ and let $v_{i,n,k}$ be the
informed value under law $i$ with $k$ offers remaining. The Bellman recursion is
$v_{i,n,0}=0$ and
\[
 v_{i,n,k+1}=v_{i,n,k}+\frac1n H_{i,n}(v_{i,n,k}),\qquad
 H_{i,n}(x)=\int_0^\infty(q_{i,n}(t)-x)_+e^{-t/n}\,dt .
\]
The functions $H_{i,n}$ converge uniformly on $[0,1]$ to
$H_i(x)=\int_0^\infty(q_i(t)-x)_+dt$. The error is at most
$\|q_{i,n}-q_i\|_1+\int_0^\infty q_i(t)(1-e^{-t/n})dt$, which tends to zero.
Linearly interpolate the values $v_{i,n,k}$ at $k/n$. Their slopes are uniformly
bounded, and summing the recursion shows that every subsequential limit solves
$v_i'(h)=H_i(v_i(h))$, $v_i(0)=0$. Since $H_i$ is nonincreasing, the squared
distance between any two solutions is nonincreasing. The interpolants thus
converge uniformly to the unique solution.

An offer of at least $q_0(1)=1/4$ corresponds to $T\le1$ under either law.
The gambler can wait for such an offer, which appears with probability
$1-e^{-1}$ in $n$ draws. In particular $v_i(1)\ge(1-e^{-1})/4>q_0(4)=1/25$.
If the two trajectories
coincided, their differential equations would give $H_0(x)=H_1(x)$ for every
$0<x<1/25$. Differentiation gives $H_i'(x)=-q_i^{-1}(x)$ there. This would
force the quantiles to agree on $(4,\infty)$.

After interchanging the laws if necessary, continuity and uniform convergence
give $0<h_-<h_+<1$, $0<u<v<1$ and $\eta>0$ such that, for all sufficiently
large $n$ on the subsequence,
\begin{equation}\label{eq:conflict}
v_{0,n,k}\le u-\eta<v+\eta\le v_{1,n,k}
\qquad (h_-\le k/n\le h_+).
\end{equation}
The trajectories are positive at $h_-$ and nondecreasing. Reducing $\eta$,
we can choose $0<\ell<u$ so that both informed thresholds exceed
$\ell+\eta$ whenever $k/n\ge h_-$.

Couple the offers independently across dates, assigning the common mass $\nu_n$
to identical offers at each date, and use the same private seed for both runs.
Consider paths on which all offers agree, exactly one lies in $[u,v]$, and the
others lie in $[0,\ell]$. Require the offer in $[u,v]$ to arrive at a date $j$
with $(n-j)/n\in[h_-,h_+]$. There are at least $cn$ possible dates and their
events are disjoint. By \eqref{eq:overlap}, these paths have total probability
at least
\[
 cn\,\frac{c_{[u,v],B}}n(1-K_{B,\ell}/n)^{n-1},
\]
bounded away from zero on the subsequence.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:main}]
Under a fixed law $F$, put $c_j=V_{n-j}(F)$. Conditional on reaching $j$,
the informed value before the offer is $\mathbb E_F\max(X_j,c_j)$.
Subtract the payoff $X_j$ on acceptance and the continuation $c_j$ on
rejection. The continuation terms telescope in expectation, giving
\[
 V_n(F)-\mathbb E_F X_\tau
 =\mathbb E_F\sum_{j=1}^n
 \left[\mathbf{1}_{\{\tau=j\}}(c_j-X_j)_+
       +\mathbf{1}_{\{\tau>j\}}(X_j-c_j)_+\right].
\]
On the coupled paths above, accepting before date $j$ loses at least $\eta$
under both laws. If the gambler reaches the offer in $[u,v]$, he takes the
same action on both paths. By \eqref{eq:conflict}, acceptance loses at least
$\eta$ under law $1$ and rejection loses at least $\eta$ under law $0$. The
summands are nonnegative on every other path. The sum of the two expected
regrets is therefore at least $\eta$ times the probability of the coupled event.

If the uniform bound failed, there would be a sequence of horizons, report
sets with $S_n(J)\le B$, and common rules for which both regrets tend to zero.
The coupled event gives a further subsequence on which their sum stays
bounded away from zero. Finally, dividing all offers by
$M$ normalizes the full mean to one and divides the regret by $M$.
\end{proof}

\section{Precision and placement of the reports}\label{sec:precision}

In this section $n\in J_n$ and $\mu_n$ is exact. Measure offers in units of
$\mu_n$, so $\mu_n=1$. The gambler knows $\delta_n\ge0$ and receives a
vector $y$ with $y_n=1$ and $|y_j-\mu_j(F)|\le\delta_n$ at the other
reported horizons. Write $\mathcal Y_n(F)$ for the set of such vectors and put
\[
\begin{aligned}
 \mathcal R_n(J_n,\delta_n)&=\inf_A\sup_{F:\,\mu_n(F)=1}
 \sup_{y\in\mathcal Y_n(F)}\bigl(V_n(F)-\mathbb E_F X_{\tau_A(y)}\bigr),\\
 \mathcal P_n(J_n,\delta_n)&=\sup_A\inf_{F:\,\mu_n(F)=1}
 \inf_{y\in\mathcal Y_n(F)}\mathbb E_F X_{\tau_A(y)} .
\end{aligned}
\]
To measure how widely the reports are spread, let $E_n=J_n/n$ and for
each integer $k\ge1$ define
\[
 N_n(k)=\max\{|D|:D\subseteq E_n,\ |s-t|>\delta_n^{1/k}
                  \text{ for all distinct }s,t\in D\}.
\]
Thus $N_n(k)$ counts how many fractions one can keep at a prescribed
separation. For exact reports $N_n(k)=|J_n|$ at every order $k$.

\begin{theorem}[Precision of reported means]\label{th:noise}
Fix $a>0$ and suppose $1\in E_n\subseteq[a,1]$. Then
\[
 \mathcal R_n(J_n,\delta_n)\to0
 \quad\Longleftrightarrow\quad
 \mathcal P_n(J_n,\delta_n)\to\Gamma_\star
 \quad\Longleftrightarrow\quad
 N_n(k)\to\infty\ \text{for every fixed integer }k\ge1 .
\]
Whenever $N_n(2k)\ge k$, deterministic thresholds give
$\mathcal R_n(J_n,\delta_n)\le C/\sqrt{ak}$ for an absolute $C$.
If the separation condition fails,
there are $\varepsilon>0$ and a subsequence on which two bounded normalized
laws admit the same report vector and every common randomized adaptive
rule earns at most $\Gamma_\star-\varepsilon$ on one of them.
\end{theorem}

\begin{proof}
For the observed vector $y$, use \eqref{eq:rule} with the compact set
\[
 \Lambda_n(y)=\{\lambda\in\mathcal P([0,1]):
 |P_\lambda(j/n)-y_j|\le\delta_n\text{ for }j\in J_n\setminus\{n\}\}.
\]
Here $\mathcal P([0,1])$ denotes the probability measures on $[0,1]$.
This set contains $\lambda_F$ and has closed graph.

\emph{Sufficiency.}
Suppose $N_n(2k)\ge k$ and $k\ge3$. Choose $k$ nodes $s_1,\ldots,s_k$
at pairwise distances greater than $\eta=\delta_n^{1/(2k)}$.
For any two compatible measures the holomorphic function
$f(s)=(P_\lambda(s)-P_{\lambda'}(s))/(1+s)$ is bounded by $8$ in the
right half-plane and by $2\delta_n$ on $E_n$. With
$b_t(s)=(s-t)/(s+t)$, set
\[
 g(s)=\sum_{i=1}^k f(s_i)\prod_{\ell\ne i}
                 \frac{b_{s_\ell}(s)}{b_{s_\ell}(s_i)} .
\]
Then $g(s_i)=f(s_i)$ and each denominator has modulus at least $\eta/2$.
Since $\delta_n=\eta^{2k}$ and $(k-1)\eta\le1$, we have
$\|g\|_\infty\le 2^k k\eta^{k+1}\le C e^{-k}$ on the half-plane.
For $\eta=0$ we have $g=0$ directly.
Dividing out the $k$ zeros of $f-g$ as in Lemma~\ref{lem:product} gives
\[
 |f(s)|\le\|g\|_\infty+(8+\|g\|_\infty)
              \prod_{i=1}^k |b_{s_i}(s)|\qquad(s>0).
\]
Since $\sum_i s_i\ge ak$, the product is at most $e^{-ak/(2r)}$
on $[1/r,4r]$. Thus $\Delta_r(\Lambda_n(y))\le C r e^{-ak/(2r)}$.
For $ak$ large take $r=\lfloor c\sqrt{ak}\rfloor$ with $c>0$ sufficiently
small in Lemma~\ref{lem:recovery}, as in the exact case. This gives
the stated bound uniformly over feasible $y$. For bounded $ak$ use
$\mathcal R_n(J_n,\delta_n)\le1$. If $N_n(2k)\to\infty$ for each fixed
$k$, we can let $k$ grow arbitrarily large, proving vanishing regret.
The informed guarantee and its asymptotic sharpness imply convergence
of the prophet ratio.

\emph{Necessity.}
Theorem~\ref{th:macro} below gives a pair of normalized laws agreeing
exactly at any bounded number of prescribed horizons in $[an,n]$ including
$n$. Every common rule loses a fixed amount below $\Gamma_\star$ on one
law, uniformly over the placement of these horizons. We select the exact
matches so that one law's entire vector of true reports is admissible
for the other law.

Suppose $N_n(k)$ stays bounded along a subsequence for some fixed $k$.
Pass to a further subsequence on which either $\delta_n\to0$ or
$\delta_n\ge c>0$. In the first case, a maximal separated subset covers
$E_n$ by a bounded number of intervals of radius $\delta_n^{1/k}$ about
its points. In each interval choose $k+1$ reported nodes, or all the
nodes if fewer are available. Match the laws at all chosen nodes and at
$1$. At an unmatched node $s$ the $k+1$ matches in its interval give,
by \eqref{eq:product},
\[
 |P_{\lambda_F}(s)-P_{\lambda_{F'}}(s)|
 \le 16\left(\frac{\delta_n^{1/k}}a\right)^{k+1}
 \le\delta_n
\]
eventually. When $\delta_n=0$ every node is matched.
In the second case, partition $[a,1]$ into finitely many intervals of
length at most $ac/8$. Match one reported node per occupied interval
and also $1$. A single factor in \eqref{eq:product} now bounds the
difference by $c$ throughout each occupied interval.
This proves the claimed obstruction. Since each informed value is at
least $\Gamma_\star$, it also precludes vanishing regret.
\end{proof}

\begin{corollary}[Consecutive and dense reports]\label{cor:placements}
For $J_n=\{n-k_n+1,\ldots,n\}$ with $k_n\to\infty$ and $w_n=k_n/n\to0$,
uniform recovery holds if and only if $\delta_n=o(w_n^k)$ for every
fixed integer $k\ge1$. If $E_n\subseteq[a,1]$ becomes dense in $[a,1]$
for fixed $0<a<1$, in the sense that
$\sup_{s\in[a,1]}\min_{t\in E_n}|s-t|\to0$, uniform recovery holds if
and only if $\delta_n\to0$. Both criteria also characterize convergence
to the sharp prophet ratio.
\end{corollary}

\begin{proof}
In the consecutive case, any fixed number of approximately equally
spaced nodes can be chosen with separation of order $w_n$. Conversely,
a required separation of at least $c w_n$ permits at most $1+1/c$ nodes.
In the dense case, approximate any fixed finite grid of distinct points
by reported fractions and apply Theorem~\ref{th:noise}.
\end{proof}

For $k_n=\lfloor\sqrt n\rfloor$ and $\delta_n=1/n$, all consecutive
fractions lie in an interval shorter than $\delta_n^{1/2}$, so $N_n(2)=1$.
In terms of precision
$B_n=\log_2(1/\delta_n)$, the last $k_n$ horizons in the corollary
require $B_n/\log_2(n/k_n)\to\infty$. Dense placements need only $B_n\to\infty$.

\section{The half-horizon mean and the prophet ratio}\label{sec:macro}

Let $n=2m$ and scale the offers so that $\mu_{2m}=1$. The additional report
$\rho=\mu_m$ gives the mean of the largest offer in either half of the sequence.
For a whole interval of values of $\rho$, a gambler who knows both means can
still fall short of the classical prophet ratio.

\begin{theorem}[A finite list of long horizons]\label{th:macro}
There are $\varepsilon>0$, $\rho\in(1/2,1)$, and $m_0$ such that for every
$m\ge m_0$ two bounded laws satisfy
\[
  \mu_{2m}(F_0)=\mu_{2m}(F_1)=1,\qquad
  \mu_m(F_0)=\mu_m(F_1)=\rho .
\]
Even when the gambler knows the pair, every randomized adaptive rule earns
at most $\Gamma_\star-\varepsilon$ on one of the two laws.
One may take $\rho=p_{1/2}=0.627585\ldots$ from \eqref{eq:targetprofile}. The
bound holds with the same positive gap throughout an open interval about
$p_{1/2}$.

More generally, fix a finite $S\subseteq(0,1]\cap\mathbb Q$ containing $1$.
For all sufficiently large $n$ with $sn$ integral for every $s\in S$, two
bounded laws agree at every $\mu_{sn}$, have $\mu_n=1$, and force a gap
$\varepsilon_S>0$ below $\Gamma_\star$ for every common rule. The gap, the
reported means and an upper bound on the offers can all be chosen independently
of $n$.

If the horizons vary with $n$, fix $0<a\le1$ and $k\ge1$. There are
$\varepsilon_{a,k}>0$ and $N_{a,k}$ such that, for $n\ge N_{a,k}$, any list
of at most $k$ distinct horizons in $[an,n]$ containing $n$ admits two
bounded laws with $\mu_n=1$ and identical reports on which no common rule
can earn more than $\Gamma_\star-\varepsilon_{a,k}$ under both laws.
\end{theorem}

\begin{corollary}[Long horizons and the sharp ratio]\label{cor:longprophet}
For fixed $0<a\le1$ and nonempty $J_n\subseteq[an,n]$,
\[
 \mathcal P_n(J_n)\to\Gamma_\star
 \quad\Longleftrightarrow\quad |J_n|\to\infty .
\]
For equally spaced reports, let
$\Gamma_k=\inf_{m\ge1}\mathcal P_{km}(\{m,2m,\ldots,km\})$.
Then $0<\Gamma_\star-\Gamma_k\le C/\sqrt k$ for every $k\ge1$.
\end{corollary}

\begin{proof}
If $|J_n|$ stays bounded on a subsequence, apply Theorem~\ref{th:macro}
to $J_n\cup\{n\}$. The gap persists after dropping any extra report.
If $|J_n|\to\infty$, Corollary~\ref{cor:prefix} gives vanishing regret.
The informed ratio tends to $\Gamma_\star$, proving the equivalence.
For fixed $k$, Theorem~\ref{th:macro} with $a=1/k$ gives the strict gap.
Since the sum of the $k$ fractions is $(k+1)/2$ for every $m$, the upper
bound on the gap follows from Theorem~\ref{th:main} and the informed
guarantee at every horizon.
\end{proof}

For $k=2$, ignoring the half-horizon mean gives the lower bound
$0.7419\le\Gamma_2$ \cite{Feng}. With exactly two offers, the second mean
strictly improves the minimax ratio, from at most $332/389$ to
$(2+\sqrt 2)/4$ (Corollary~\ref{cor:second}). Whether this strict improvement
holds over all even horizons for unrestricted offer laws remains open.
For known finite families whose distribution functions cross pairwise
at most once, the second mean identifies the law. Appendix~\ref{sec:cross}
shows that one mean can still leave a strict gap in this class.

\subsection{The extremal threshold and its first variation}\label{sec:stationary}

We start from the extremal Poisson process of Feng et al.\
\cite[Appendix~C.1]{Feng}. To construct a second process we add offers
below a small value $c$, then adjust the intensity on a higher interval
to restore all the reported means. The difficulty is to preserve a
strict loss for the original optimal rule. We first show that a small
adjustment on the higher interval changes its normalized payoff only
to second order.

Write $b=\Gamma_\star=(1+D)^{-1}$, where $D>0$ solves
\[
 \int_0^1\frac{dy}{d(y)}=1,\qquad d(y)=D+y-y\log y,\qquad d(0)=D .
\]
Offers on $[0,1]$ arrive with Poisson intensity $dt\,\nu(dx)$ on values
$x\in(0,b]$. We allow infinitely many small offers but require
$\int x\,\nu(dx)<\infty$. The gambler observes each mark at its arrival
and must decide then whether to take it and stop. Write
$r_\nu(x)=\nu((x,b])$. The maximum over an interval of length $s$ has
cdf $\exp[-s r_\nu(x)]$ for $0<x<b$ and mean
\[
 m_s(\nu)=\int_0^b(1-e^{-s r_\nu(x)})\,dx .
\]
Let $Y$ be the selected offer and $T$ its arrival time, taking $(Y,T)=(0,1)$
if no offer is accepted. Use payoff $Y+h_\nu T$, where $h_\nu=1-m_1(\nu)$.
The term $h_\nu T$ is the limiting reward from waiting for a rare high offer
until time $T$. Section~\ref{sec:finite} introduces that offer at a finite value.

Define $x(y)$, its inverse $G$, and the threshold $\theta$ by
\[
 A=\frac{b}{\int_0^1 d(z)^{-2}\,dz},\qquad x(y)=A\int_0^y d(z)^{-2}\,dz,\qquad
 t(y)=\int_y^1\frac{dz}{d(z)},\qquad \theta(t(y))=x(y).
\]
The base intensity $\nu_0$ is the image of $dy/y$ under $y\mapsto x(y)$. It
has finite first moment since $x(y)=O(y)$ at zero. Its tail is
$r_0(x)=-\log G(x)$, so $G$ is the cdf of the maximum at time one. Let $A_*$
take the first offer above $\theta(t)$. For $h_0=1-m_1(\nu_0)$, integration by
parts gives $h_0=1-b+A\int_0^1y/d(y)^2\,dy=Ab$, using
$(y/d(y))'=(D+y)/d(y)^2$. Differentiation gives
\begin{equation}\label{eq:priceode}
-\theta'(t)=h_0+\int_{\theta(t)}^b r_0(x)\,dx,\qquad
\theta(0)=b,\quad \theta(1)=0.
\end{equation}
The survival probability of $A_*$ at $t$ is
$P_0(t)=\exp[-\int_0^t r_0(\theta(u))\,du]$. Changing variables from $t$ to
$y$ gives
\begin{equation}\label{eq:survival}
P_0(t(y))=b\,d(y),\qquad
\int_{t(y)}^1 P_0(u)\,du=b y,\qquad \int_0^1 P_0(u)\,du=b.
\end{equation}
In particular $P_0(1)=bD>0$, so the number of marks above the threshold
has finite mean $-\log(bD)$. The first such mark is therefore well
defined whenever there is one.

\begin{lemma}[Stationarity of the extremal rule]\label{lem:stationary}
Let $f_1,\ldots,f_k$ be smooth functions supported in a compact subinterval
of $(0,b)$. For $v$ near zero let $\nu_v$ have tail $r_v=r_0+\sum_i v_i f_i$
and put $h_v=1-m_1(\nu_v)$. Follow $A_*$ until $u\in[0,1]$. If it is still
active, stop at $u$ with payment $\theta(u)$. The resulting selection
$(Y^u,T^u)$ satisfies, uniformly in $u$,
\begin{equation}\label{eq:stationary}
\Phi(v,u):=\mathbb E_v[Y^u+h_vT^u]
   =b+O\big(\|v\|^2+(1-u)\|v\|\big).
\end{equation}
\end{lemma}

\begin{proof}
On the support of the $f_i$, $-r_0'$ is continuous and strictly positive, so
$r_v$ is an intensity tail for all sufficiently small $v$. With
$P_v(t)=\exp[-\int_0^t r_v(\theta(w))\,dw]$, the intensity of a selection
$(t,z)$ with $z>\theta(t)$ is $P_v(t)\,dt\,\nu_v(dz)$. Integrate the derivative
of $P_v(t)\theta(t)$ and use \eqref{eq:priceode} to obtain
\begin{equation}\label{eq:variation}
\Phi(v,u)-b=\int_0^u P_v(t)
\left[h_v-h_0+\int_{\theta(t)}^b (r_v-r_0)(z)\,dz\right]dt.
\end{equation}
At $u=1$ the derivative with respect to $v_i$ at zero is
\[
 -b\int_0^b G(z)f_i(z)\,dz+
 \int_0^b f_i(z)\int_{t(G(z))}^1P_0(t)\,dt\,dz=0
\]
by \eqref{eq:survival}. The exponential formulas for $P_v$ and $h_v$ give
bounded second derivatives near $v=0$. Taylor's theorem gives
$\Phi(v,1)=b+O(\|v\|^2)$. The bracket in \eqref{eq:variation} is uniformly
$O(\|v\|)$, so truncating the integral at $u$ costs $O((1-u)\|v\|)$.
\end{proof}

\subsection{Matching the reported means}\label{sec:matching}

Write $S=\{s_1,\ldots,s_k\}$ and $\sigma=\min S$. Choose an open interval
$I$ with closure in $(b/3,2b/3)$ and a smooth nonnegative function $\psi$
supported in $I$ and positive on a subinterval. Set
\[
 f_i(z)=\psi(z)s_i G(z)^{s_i},\qquad
 \mathcal M(v)_i=m_{s_i}(\nu_v)-m_{s_i}(\nu_0).
\]
The Jacobian of $\mathcal M$ at zero is the Gram matrix
\[
 J_{ij}=\int_I\psi(z)\,[s_iG(z)^{s_i}]\,[s_jG(z)^{s_j}]\,dz .
\]
The functions $y^{s_i}$ are linearly independent on every open subinterval
of $(0,1)$. Indeed, setting $y=e^w$ and taking successive derivatives gives
a Vandermonde matrix in the distinct $s_i$. Thus $J$ is positive definite
and $\mathcal M$ has a local inverse with $\|\mathcal M^{-1}(z)\|=O(\|z\|)$.

Let $\kappa_c$ be the uniform probability measure on $[c/2,c]$ for $0<c<b/3$
and put $k_c(z)=\kappa_c((z,c])$. Adding intensity $L\kappa_c$ to $\nu_v$
increases $m_s$ by
\begin{equation}\label{eq:lowchange}
g_{s,L}(c)=\int_0^c G(z)^s\big(1-e^{-sLk_c(z)}\big)\,dz
\quad\longrightarrow\quad
g_s(c)=\int_0^c G(z)^s\,dz \qquad (L\to\infty).
\end{equation}
The increase is independent of $v$ because all $f_i$ vanish below $c$.
From $x'(0)=A/D^2$ we have $G(z)\sim D^2z/A$ at zero, whence
\begin{equation}\label{eq:loworder}
g_s(c)=O(c^{1+s}),\qquad g_1(c)\sim\frac{D^2}{2A}c^2.
\end{equation}
Take $v_L=\mathcal M^{-1}(-(g_{s,L}(c))_{s\in S})$ and
$v_\infty=\mathcal M^{-1}(-(g_s(c))_{s\in S})$. For sufficiently small $c$
these vectors exist for all $L$, their norms are $O(c^{1+\sigma})$, and
$v_L\to v_\infty$. By the definitions of $v_L$ and $v_\infty$,
\begin{equation}\label{eq:calibration}
m_s(\nu_{v_L}+L\kappa_c)=m_s(\nu_0)\quad (s\in S),\qquad
h_{v_\infty}=h_0+g_1(c).
\end{equation}

\begin{lemma}[Payoff after matching]\label{lem:pricedrop}
For some $c>0$ and finite $L$, the intensity $\nu_1=\nu_{v_L}+L\kappa_c$
satisfies $m_s(\nu_1)=m_s(\nu_0)$ for all $s\in S$ and
$\mathbb E_1[Y_{A_*}+h_0 T_{A_*}]<b$.
\end{lemma}

\begin{proof}
The threshold first reaches $c$ at $t_c=t(G(c))$. Before $t_c$ the rule
rejects every added offer. Conditional on still being active at $t_c$, it
stops at a time tending in probability to $t_c$ and a value tending in
probability to $c$ as $L\to\infty$. To see this, fix $0<\eta<1-t_c$.
The mean number of eligible added offers in $(t_c,t_c+\eta)$ is
$L\int_{t_c}^{t_c+\eta}k_c(\theta(t))\,dt\to\infty$, and their values lie
in $[\theta(t_c+\eta),c]$. The probability of an eligible original offer
during this interval is at most $\eta r_{v_L}(\theta(t_c+\eta))$, tending to
zero with $\eta$ uniformly in $L$.

The original intensities for $v_L$ and $v_\infty$ differ only on $I$, where
their densities differ in $L^1$ by $O(\|v_L-v_\infty\|)$. Their paths
therefore agree under a coupling with probability tending to one.
The values and times are bounded. Using $h_{v_\infty}-h_0=g_1(c)$ gives
\begin{equation}\label{eq:pricedrop}
\lim_{L\to\infty}\mathbb E_{\nu_{v_L}+L\kappa_c}[Y_{A_*}+h_0T_{A_*}]
=\Phi(v_\infty,t_c)-g_1(c)\int_0^{t_c}P_{v_\infty}(t)\,dt .
\end{equation}
As $c\downarrow0$, $1-t_c=\int_0^{G(c)}d(z)^{-1}dz=O(c)$ and
$\int_0^{t_c}P_{v_\infty}(t)\,dt\to b$ by \eqref{eq:survival}. The error in
\eqref{eq:stationary} is $O(c^{2+2\sigma}+c^{2+\sigma})=o(c^2)$.
Substituting \eqref{eq:loworder} in \eqref{eq:pricedrop} gives
$b-bD^2c^2/(2A)+o(c^2)$. Choose $c$ so that this limit is less than $b$,
then $L$ finite and large enough for the same strict inequality.
\end{proof}

\subsection{Adaptive rules and finite horizons}\label{sec:finite}

Write $R_j(B)=\mathbb E_j[Y_B+h_0T_B]$ for the payoff of a rule $B$ under
$\nu_j$. The two processes have the same $h_0$ by \eqref{eq:calibration}.
A rule nearly optimal under $\nu_0$ must take the same decisions as $A_*$
with high probability up to any fixed time $u<1$.

\begin{lemma}[A common rule on the two processes]\label{lem:poissonregret}
There is a $\delta>0$ such that $\min_{j=0,1}R_j(B)\le b-\delta$ for every
randomized adaptive rule $B$.
\end{lemma}

\begin{proof}
Integrating \eqref{eq:priceode} up to $T_B$ and applying the Poisson compensation
formula gives the regret identity of Feng et al.~\cite[Appendix~C.1]{Feng},
\begin{equation}\label{eq:poissonregret}
b-R_0(B)=\mathbb E_0\!\left[
 \sum_{\text{marks }(t,z)\text{ rejected while active}}(z-\theta(t))_+
 +(\theta(T_B)-Y_B)_+\right].
\end{equation}
In fact the indicator that the rule is still active just before $t$ is predictable.
The compensator of all positive excesses seen before stopping is therefore
$\int_0^{T_B}\int_{\theta(t)}^b r_0(x)\,dx\,dt$. Subtracting the selected offer
leaves the two terms in \eqref{eq:poissonregret}. They are integrable since
$\int z\,\nu_0(dz)<\infty$. In particular $R_0(A_*)=b$.

Suppose $R_0(B_\ell)\to b$. On the same path and private seed, let $E_{\ell,u}$
mean that $B_\ell$ and $A_*$ first disagree by time $u<1$. A disagreement at
distance greater than $a$ from the threshold costs at least $a$ in
\eqref{eq:poissonregret}. For $0<a<\theta(u)/2$ this gives
\[
 \mathbb P_0(E_{\ell,u})\le\frac{b-R_0(B_\ell)}a+
       \int_0^u\nu_0\{z:|z-\theta(t)|\le a\}\,dt .
\]
Above $\theta(u)/2$ the intensity is finite and has a density, so the integral
tends to zero as $a\downarrow0$. Taking $\ell\to\infty$ first gives
$\mathbb P_0(E_{\ell,u})\to0$. On $I\cup[c/2,c]$ both intensities are finite
and $\nu_1\ll\nu_0$. Elsewhere they coincide. The path law under $\nu_1$ is
therefore absolutely continuous with respect to the path law under $\nu_0$,
also after adjoining the independent seed. Hence $\mathbb P_1(E_{\ell,u})\to0$.

If the two rules agree through $u$, their payoffs can differ only if both are
still active. The difference in selected values is then bounded by the sum of
the remaining marks. Thus
\[
 |R_1(B_\ell)-R_1(A_*)|\le(b+h_0)\mathbb P_1(E_{\ell,u})
       +(1-u)\left(h_0+\int z\,\nu_1(dz)\right).
\]
Let $\ell\to\infty$ and then $u\uparrow1$. Every sequence with $R_0(B_\ell)\to b$
has $R_1(B_\ell)\to R_1(A_*)<b$, which proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:macro} for fixed horizon fractions]
For each $s\in S$ prescribe the mean
\begin{equation}\label{eq:targetprofile}
p_s=m_s(\nu_0)+s h_0
= A\int_0^1\frac{1-y^s}{d(y)^2}\,dy+s A b.
\end{equation}
Thus $p_1=1$ and $\rho=p_{1/2}$ when $1/2\in S$.
Independently of the ordinary marks, introduce a high offer of value
\[
 H_\lambda=\frac{1-e^{-\lambda}m_1(\nu_0)}{1-e^{-\lambda}}
\]
at Poisson rate $\lambda$ under both laws. We have $H_\lambda>1$ and
$\lambda H_\lambda\to h_0$ as $\lambda\downarrow0$. If $\xi$ is the intensity
of the ordinary marks, the maximum at horizon $s$ now has mean
$e^{-\lambda s}m_s(\xi)+(1-e^{-\lambda s})H_\lambda$.

To match $p_s$ we therefore need ordinary means
$e^{\lambda s}[p_s-(1-e^{-\lambda s})H_\lambda]$. These equal $m_1(\nu_0)$
at $s=1$ and differ from $m_s(\nu_0)$ by $O(\lambda)$ at the other nodes.
The Jacobian of the ordinary means is invertible at both $0$ and $v_L$ in
Section~\ref{sec:matching}, and the low offers contribute a term independent of
$v$. Moving the two parameter vectors by $O(\lambda)$ gives the required means.
Write $\xi_{j,\lambda}$ for the adjusted ordinary intensities. Their path laws
converge in total variation to those for $\nu_j$, by the coupling in
Lemma~\ref{lem:pricedrop}.

Taking the first high offer that arrives before stopping is optimal under
either law. On paths of ordinary offers the policy uses some common rule $B$.
Conditional on that path and seed, its expected reward is
\[
 e^{-\lambda T_B}Y_B+(1-e^{-\lambda T_B})H_\lambda .
\]
This converges to $Y_B+h_0T_B$ uniformly in $0\le T_B\le1$ and $0\le Y_B\le b$.
The latter reward is bounded by $b+h_0$, so convergence of the ordinary path
laws also controls its expectations uniformly in $B$. By
Lemma~\ref{lem:poissonregret}, we may fix $\lambda>0$ so small that every
common rule earns at most $b-\delta/2$ on one of the augmented processes.

Divide $[0,1]$ into $n$ equal intervals and take the maximum mark in each,
with value zero in an empty interval. These are $n$ independent offers from
the same law $F_{j,n}$ on process $j$. For $s\in S$ their maximum over the
first $sn$ intervals is the process maximum up to $s$, so $\mu_{sn}(F_{j,n})=p_s$.

To compare stopping rewards, fix $0<a<b$. In each interval a continuous-time
gambler presents the discrete rule with the first mark exceeding $a$ at its
arrival. If none arrives, he presents the interval maximum at its endpoint.
If instructed to accept this past offer, he declines all remaining offers
and earns zero.
Whenever an interval contains at most one mark above $a$, the rule sees its
true maximum. Thus if every interval has this property, the only possible
loss in the simulation is an accepted value at most $a$.

Set $Q=\lambda+\max_j\xi_{j,\lambda}((a,b])$. The probability that any interval
contains two or more marks above $a$ is at most $Q^2/(2n)$, by the second
factorial moment of its Poisson count and a union bound. Under either law the
discrete reward thus exceeds the simulated reward by at most
$a+H_\lambda Q^2/(2n)$ in expectation. Take $a<\delta/8$ and then $n$ large
enough that the second term is at most $\delta/8$. This gives the fixed-list
gap $\varepsilon_S=\delta/4$. For $S=\{1/2,1\}$, the two independent
half-maxima are positive and nondegenerate, so $1/2<p_{1/2}<1$.

Keep $\lambda$ fixed and vary the target $p_{1/2}$ in a neighborhood of its
original value. The local inverses vary the two parameter vectors continuously,
so the path laws vary continuously in total variation. All rewards are bounded
by $H_\lambda$ and the rates above $a$ stay locally bounded. On a sufficiently
small open interval the positive gap and the lower bound on $n$ are uniform.
\end{proof}

\subsection{Varying the reported horizons}\label{sec:moving}

\begin{proof}[Proof of the uniform bound in Theorem~\ref{th:macro}]
Take any sequence $n_i\to\infty$ with at most $k$ distinct reported fractions
in $[a,1]$, including $1$. Pass to a subsequence on which the number of fractions
is constant and each ordered fraction converges. When $p$ fractions approach
the same point $s$, match the limiting quantities
\[
 \left.\frac1{j!}\partial_t^j m_t(\nu)\right|_{t=s},\qquad 0\le j<p .
\]
The Gram matrix in Section~\ref{sec:matching} now uses
\[
 g_{s,j}(x)=\left.\frac1{j!}\partial_t^j[tG(x)^t]\right|_{t=s},
 \qquad f_{s,j}(x)=\psi(x)g_{s,j}(x).
\]
Writing $w=\log G(x)$ expresses each $g_{s,j}$ as $e^{sw}$ times a polynomial
of degree $j$ with nonzero leading coefficient. A linear dependence on an
interval would extend to all real $w$. Divide by the largest exponential and
let $w\to\infty$. Its polynomial must vanish. Induction over the exponents
then gives linear independence and an invertible Jacobian.

For $s\ge a$ the derivatives of $g_{s,L}(c)$ in \eqref{eq:lowchange} through
order $k-1$ are $O(c^{1+a}(1+|\log c|^{k-1}))=o(c)$ uniformly in $L$, and
converge to those of $g_s(c)$ as $L\to\infty$. Indeed,
$|\log G(x)-Lk_c(x)|^j e^{-sLk_c(x)}$ is bounded by a constant times
$1+|\log G(x)|^j$, and $G(x)\sim D^2x/A$ at zero. The local inverse
therefore gives $\|v_L\|,\|v_\infty\|=o(c)$ for these derivative constraints.
The error in \eqref{eq:stationary} at $t_c$ is $o(c^2)$,
while the mean at $s=1$ still contributes the loss
$g_1(c)\int_0^{t_c}P_{v_\infty}(t)\,dt$ in \eqref{eq:pricedrop}. As before,
choose $c$, $L$ and a vector $v_*$ matching the limiting constraints with
the strict gap of Lemma~\ref{lem:poissonregret}. The Jacobian at $v_*$ remains
invertible.

For $p$ distinct nearby nodes $t_0,\ldots,t_{p-1}$, matching the evaluations
is equivalent to matching the successive divided differences on
$t_0,\ldots,t_j$, $0\le j<p$. For a smooth function $f$ the latter is the
integral of $f^{(j)}(\sum_{\ell=0}^j u_\ell t_\ell)$ over the standard simplex
in barycentric coordinates. It thus extends smoothly to coincident nodes, with
value $f^{(j)}(s)/j!$ when all equal $s$.

Apply the implicit function theorem to these divided differences of
$t\mapsto m_t(\nu_v+L\kappa_c)-m_t(\nu_0)$, using the nodes as parameters.
The integrals are smooth in $v,t$ near the limiting nodes. The equations
hold there at $v_*$ with invertible Jacobian, so there are $v_i\to v_*$
matching the ordinary means at the actual nodes. The intensity densities
change only on $I$ and converge in $L^1$, hence the path laws converge in
total variation. Add the same offer $H_\lambda$ to both processes at rate
$\lambda$. This normalizes the full mean and preserves the equalities at all
the nodes. Choose $\lambda$ small enough to preserve a positive gap for the
limiting processes. Since the rewards are bounded by $H_\lambda$, that gap
persists for large $i$. For a fixed cutoff in the interval simulation, the
rates above the cutoff remain bounded along the subsequence, so the discrete
laws retain a positive gap as well.

Failure of a uniform bound would give a sequence of lists on which no matched
pair forces a gap of $1/i$. The subsequence just constructed contradicts
that choice.
\end{proof}

\section{Short-horizon reports for the prophet ratio}\label{sec:shortprophet}

For the base quantile $q_0(t)=(1+t)^{-2}$ in Section~\ref{sec:perturb},
$H_0(x)=(1-\sqrt x)^2$ on $[0,1]$. Integrating $v_0'=H_0(v_0)$ gives
$v_0(1)=(1-1/u)^2$, where
$u>1$ solves $u-\log u=3/2$. Dividing by the full mean gives
\[
 \frac{(1-1/u)^2}{\int_0^\infty e^{-t}(1+t)^{-2}\,dt}
 \approx 0.822>b .
\]
A gambler can therefore incur a fixed loss on this law and still earn a
$\Gamma_\star$ share of the prophet's reward. To obtain a gap below
$\Gamma_\star$, we start with the one-mean Poisson pair of Section~\ref{sec:finite}
and match the short-horizon reports by changing its low offers.

\begin{theorem}[Prophet bound for short horizons]\label{th:shortprophet}
There are $\eta_*,\varepsilon_*>0$ and $N$ such that, whenever $n\ge N$,
$n\in J$, and $\sum_{j\in J\setminus\{n\}}j/n\le\eta_*$,
\[
 \mathcal P_n(J)\le b-\varepsilon_* .
\]
Two bounded laws with identical reports and $\mu_n=1$ witness the bound for all
randomized adaptive rules, even if the gambler is told the pair. In particular
the bound holds for $J=\{1,\ldots,m\}\cup\{n\}$ whenever $m\le c_0\sqrt n$
for an absolute $c_0>0$.
\end{theorem}

\begin{corollary}[Short prefixes at fixed accuracy]\label{cor:fixed}
Let $m_n(\varepsilon)$ be the least $1\le m\le n$ for which
$\mathcal P_n(\{1,\ldots,m\})\ge\Gamma_\star-\varepsilon$, and let
$m_n^+(\varepsilon)$ be the corresponding minimum when $\mu_n$ is given
in addition, allowing $m=0$. There is an absolute $C$ such that for every
$0<\varepsilon<\varepsilon_*$ and all sufficiently large $n$,
\[
 c_0\sqrt n<m_n^+(\varepsilon)\le m_n(\varepsilon)
     \le\left\lceil C\sqrt n/\varepsilon\right\rceil .
\]
In particular both minima are $\Theta_\varepsilon(\sqrt n)$.
\end{corollary}

\begin{proof}
Theorem~\ref{th:shortprophet} gives the lower bound even with the extra
report. Corollary~\ref{cor:prefix} and $V_n(F)\ge\Gamma_\star\mu_n(F)$
give $\mathcal P_n(\{1,\ldots,m\})\ge\Gamma_\star-C\sqrt n/m$.
For fixed $\varepsilon$ the displayed choice of prefix length is at
most $n$ eventually.
\end{proof}

In the decreasing quantile coordinate of \eqref{eq:laplace}, high offers
correspond to small $t$. The following interpolation replaces a signed
perturbation on $[0,1]$ by one on $[1,\infty)$ with the same Laplace transform
at the reported fractions.

\begin{lemma}[Interpolation by low offers]\label{lem:interpolation}
Let $\mathcal A$ be a finite set of distinct positive numbers with
$\sum_{a\in\mathcal A}a\le1$. For every finite real signed measure $\xi$ on
$[0,1]$, there is a real $C^2$ function $w_\xi$, linear in $\xi$ and supported
on $[1,\infty)$, such that
\begin{equation}\label{eq:interpolation}
\begin{aligned}
 \int_1^\infty e^{-av}w_\xi(v)\,dv &=\int_0^1 e^{-av}\xi(dv)
       &&(a\in\mathcal A),\\
 |w_\xi^{(p)}(v)| &\le K\|\xi\|_{\rm TV}(1+v)^{-6}
       &&(v\ge0,\ p=0,1,2).
\end{aligned}
\end{equation}
Here $K$ is absolute and $\|\xi\|_{\rm TV}$ is the mass of the variation measure.
\end{lemma}

\begin{proof}
Write $\widehat\xi(s)=\int e^{-sv}\xi(dv)$ and set
\[
 D(s)=\left(\frac{s}{1+s}\right)^{12}
      \prod_{a\in\mathcal A}\frac{s-a}{s+a},\qquad
 f(s)=e^s(1+s)^4\widehat\xi(s).
\]
For $r>1$ set
\[
 I(s)=\frac{1}{2\pi i}\int_{|z|=r}
       \frac{f(z)}{z-s}\left(1-\frac{D(s)}{D(z)}\right)dz ,
\]
with positive orientation. The singularity at $z=s$ is removable. Writing
$D$ as a quotient of polynomials shows that $I$ is proper rational in $s$,
with poles only at $-1$ and the $-a$. All poles of the integrand in $z$ lie
in the closed unit disk, so the integral is independent of $r>1$. At $s=a$,
Cauchy's formula gives $I(a)=f(a)$.

On $|z|=r>1$, the product of the inverse Blaschke factors is bounded by
$\prod_a(r+a)/(r-a)\le\exp(2/(r-1))$, so $|1/D(z)|$ is bounded in terms of
$r$ alone. The derivative estimate in Lemma~\ref{lem:perturb} and the factor
$s^{12}$ bound the first six derivatives of $D(i\omega)$ uniformly. Use $r=4$
for $|\omega|\le3$ and $r=2$ for $|\omega|>3$ so that $|z-i\omega|\ge1$
on the contour. The integral defining $I(i\omega)$ and its first six
derivatives are then $O(\|\xi\|_{\rm TV})$. The inverse Laplace transform
of $e^{-s}(1+s)^{-4}I(s)$ is real, linear in $\xi$ and supported on
$[1,\infty)$. Fourier inversion and six integrations by parts as in
Lemma~\ref{lem:perturb} give the decay in \eqref{eq:interpolation}.
Evaluation at $a$ gives $\widehat\xi(a)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:shortprophet}]
Take the two Poisson processes of Section~\ref{sec:finite} for $S=\{1\}$.
Their full maxima have mean one. The ordinary marks are at most $b$ and have
finite first intensity moment. An independent stream of rate $\lambda$ offers
the common value $H_\lambda>b$. Every common policy earns less than $b$ by
a fixed amount on at least one of the processes.

\emph{Equal arrival rates.}
Discard ordinary marks below $\tau>0$ and let $r_i$ be the remaining total
arrival rate on process $i$, including the high offers. For $R>\max_i r_i$,
add marks of value $\tau$ at rate $R-r_i$. To estimate the effect on a common
policy, first add these marks at rate $R$ under both laws. A gambler on the
original processes can simulate this common stream using private randomness,
ignore the discarded marks, and forgo payment if the rule takes a simulated
offer. This costs at most $\tau$. Changing the added rate on process $i$ to
$R-r_i$ changes the path law in total variation by at most
$|\sqrt R-\sqrt{R-r_i}|$. The Poisson counts have Hellinger affinity
$\exp[-(\sqrt R-\sqrt{R-r_i})^2/2]$ and the same conditional law of arrival
times. For fixed $\tau$ the bound tends to zero as $R\to\infty$.

The maximum mean changes by at most $\tau$, since only offers of size at most
$\tau$ have been added or removed. Adjust the top value under each law by at
most $\tau/(1-e^{-\lambda})$ to restore mean one. For small $\tau$ a top offer
is recognizable and can always be accepted when reached. The adjustment
changes this rule's expected reward by at most $\tau$, since the probability
of any top offer is $1-e^{-\lambda}$. All rewards are bounded. Choosing
$\tau$ small and then $R$ large preserves a fixed gap below $b$, with common
finite arrival rate $R$ and all marks at least $\tau$.

Let $q_i^H$ on $(0,R)$ be the decreasing rearrangement of the mark intensity
under law $i$. The top values occupy $(0,\lambda)$. For $T$ exponential of
rate $1/n$, the random variable $q_i^H(T)$ if $T<R$, and zero otherwise, has
the law of the largest mark in an interval of length $1/n$. Thus $\mu_n=1$
for each law. A continuous-time gambler can present the first mark of each
interval to a discrete rule, or zero at its endpoint if it is empty. The
histories agree with the interval maxima unless some interval contains two or
more marks, which has probability at most $R^2/(2n)$. For some fixed $\delta>0$
and all sufficiently large $n$, every common rule on the $n$ draws therefore
earns at most $b-3\delta$ under one law.

\emph{Matching the short-horizon means.}
Fix $0<\rho<\min(\tau,\delta/4)$ and take $L>2R$. On $t\ge R$ attach the
same tail $p((t-R)/L)$ to both quantiles, with $p(z)=\rho(1+z)^{-2}$.
Whenever an interval is empty the gambler can simulate this low offer with
private randomness. Accepting a simulated offer costs at most $\rho$.
The common upper bound thus increases by at most $\rho$, and the two full
means increase by the same amount by \eqref{eq:laplace}.

Assume $\sum_{j\in J\setminus\{n\}}j/n\le 1/L$ and set
$\mathcal A=\{Lj/n:j\in J\setminus\{n\}\}$. Vary the top value under law $1$
by $\beta$, and let $\xi_\beta$ be the image under $t\mapsto t/L$ of
\[
 \big(q_1^H(t)-q_0^H(t)+\beta\mathbf{1}_{(0,\lambda)}(t)\big)\,dt
 \qquad(0<t<R).
\]
This measure is supported on $[0,1]$ and has variation at most $K_0(1+|\beta|)$
independently of $L,n,J$. Subtract $L^{-1}w_{\xi_\beta}(t/L)$ from the low
quantile of law $1$. By \eqref{eq:laplace} and \eqref{eq:interpolation}, the
two laws now agree at every short horizon. Their full means differ by
\[
 \beta(1-e^{-\lambda})-L^{-1}\int_L^\infty e^{-t}w_{\xi_\beta}(t/L)\,dt .
\]
This is affine in $\beta$, with constant term $O(e^{-L}/L)$ and slope
$1-e^{-\lambda}+O(e^{-L}/L)$. For large $L$, a shift
$|\beta|=O(e^{-L}/L)$ therefore matches the full means as well. Their common
value is at least one.

\emph{Information in the low offers.}
In the coordinate $z=(t-R)/L$, the new low quantile is $p(z)+e_L(z)$, where
$e_L$ vanishes near zero and
$|e_L|+|e_L'|\le K_1 L^{-1}(1+z)^{-6}$ by \eqref{eq:interpolation}.
For large $L$ it stays positive and strictly decreasing. With
$\phi=(p+e_L)^{-1}\circ p$, the inverse derivative and mean value estimates
used in \eqref{eq:overlap} give
\begin{equation}\label{eq:transport}
|\phi(z)-z|+|\phi'(z)-1|\le K_2L^{-1}(1+z)^{-3}.
\end{equation}
Hold the adjusted top value fixed and compare law $1$ before and after the
low correction. Conditional on $T\ge R$, the densities in the common
coordinate $z$ for an offer of value $p(z)$ are
$a e^{-az}$ and $a e^{-a\phi(z)}\phi'(z)$, where $a=L/n\le1$ for large $n$.
Their squared Hellinger distance is $O(a/L^2)$ by \eqref{eq:transport},
since $|\sqrt{\phi'}-1|\le|\phi'-1|$ and
$|e^{-a\phi/2}-e^{-az/2}|\le a|\phi-z|/2$. The draws agree on $T<R$, so
the bound also holds unconditionally. Hellinger affinities
multiply across independent draws, so the corrected and uncorrected laws of
the entire sequence differ in total variation by
$O(\sqrt{na}/L)=O(L^{-1/2})$, uniformly in $n,J$.

The low correction thus changes the expected reward of any common rule by
$O(L^{-1/2})$. Under both laws a top offer is recognizable and exceeds
all other possible values under that law. We may therefore require the
rule to take the first top offer it reaches. The adjustment of this value
then changes the reward by at most $|\beta|$, even if the two top values
are distinct. Choose $L$ so that the sum
of these errors is less than $\delta$, then take $n$ sufficiently large. One
of the matched laws gives reward at most $b-\delta$. Dividing the offers by
their common full mean gives the ratio bound with $\eta_*=1/L$. For a prefix
take $c_0=\sqrt{\eta_*}$, so that $m\le c_0\sqrt n$ gives
$m(m+1)/(2n)\le\eta_*$ for large $n$.
\end{proof}

\section{Nearly extremal laws at the square-root scale}\label{sec:critical}

\subsection{The profile of a nearly extremal law}

The fractions used in Theorem~\ref{th:macro} were assigned the expected
maxima $p_s$ in \eqref{eq:targetprofile}. These same numbers arise for
every sequence on which the informed gambler approaches the sharp ratio,
irrespective of which reports are available. For independent offers whose
order can be chosen, \cite[Theorem~13]{FreeOrder} states a related
characterization of near equality in terms of expected excesses. We give
a direct proof for i.i.d.\ offers that also accounts for the contribution
of rare large offers to each expected maximum.

\begin{proposition}[Limiting profile]\label{prop:profile}
If $V_n(F_n)/\mu_n(F_n)\to\Gamma_\star$, then
\[
 \frac{\mu_{\lfloor sn\rfloor}(F_n)}{\mu_n(F_n)}
   \longrightarrow p_s
   =A\int_0^1\frac{1-y^s}{d(y)^2}\,dy+sAb
   \qquad(s>0)
\]
locally uniformly in $s$. After normalizing $\mu_n(F_n)=1$,
$\lambda_{F_n}$ converges weakly to a single probability measure
$\lambda_\star$ with $q_{\lambda_\star}(t)=x(e^{-t})$ and
$h_{\lambda_\star}=Ab$, in the notation of Section~\ref{sec:stationary}.
\end{proposition}

\begin{proof}
Normalize $\mu_n(F_n)=1$. By compactness, pass to any subsequence on
which $\lambda_{F_n}\Rightarrow\lambda$ and
write $q=q_\lambda$, $h=h_\lambda$. Normalization gives
$h+\int_0^\infty e^{-z}q(z)\,dz=1$. Under $F_n$ an offer can be written
$q_{\lambda_{F_n}}(z)$, with rank $z$ exponential of rate $1/n$. An informed
gambler observing a tied value can sample its conditional rank. For a positive
bounded step function $r$ on $[0,1]$, take the first offer whose rank at date
$j$ is below $r(j/n)$. Its expected reward converges to
\begin{equation}\label{eq:rankpay}
R(r)=\int_0^1 P_r(t)\left[h+\int_0^{r(t)}q(z)dz\right]dt,\qquad
P_r(t)=\exp\left(-\int_0^t r(v)dv\right).
\end{equation}

Indeed, survival to date $j$ has probability
$\exp[-n^{-1}\sum_{\ell<j}r(\ell/n)]$. The probability measures
$q_{\lambda_{F_n}}(z)e^{-z}dz$ converge weakly to
$h\delta_0+q(z)e^{-z}dz$. Away from zero this follows by dominated convergence,
using $q_{\lambda_{F_n}}(z)\le(1-e^{-z})^{-1}$. The remaining mass is $h$ by
normalization. In particular for every fixed $a>0$,
$\int_0^a q_{\lambda_{F_n}}(z)e^{-z/n}dz\to h+\int_0^a q(z)dz$. Summing
the expected payments over the steps of $r$ gives \eqref{eq:rankpay}.

Since $V_n(F_n)\to b$, we have $R(r)\le b$. The inequality extends to positive
integrable cutoffs by approximation in $L^1$. The survival probabilities converge
uniformly. The function $a\mapsto\int_0^a q(z)dz$ is uniformly continuous on
bounded intervals and has at most linear growth. Truncation and uniform
integrability therefore give convergence of the inner integrals in $L^1$.

Use the rank cutoff $r_*(t(y))=-\log y$ of the extremal Poisson process
in Section~\ref{sec:stationary} \cite[Appendix~C.1]{Feng}. It is integrable
and strictly increasing in time, with $r_*(t)>0$ in the interior.
By \eqref{eq:survival}, its survival probability satisfies
$P_*(t(y))=b\,d(y)$ and $\int_{t(y)}^1P_*(v)\,dv=by$. In
\eqref{eq:rankpay} the coefficient of $q(z)$ is therefore $be^{-z}$ and
that of $h$ is $b$. Hence $R(r_*)=b$ on every normalized profile.
On the present limit $R(r)\le b$, so $r_*$ maximizes the reward.

Vary $r_*$ by $\alpha\varphi$ for a smooth function $\varphi$ supported strictly
inside $(0,1)$. Both signs of $\alpha$ are admissible near zero. Differentiating
\eqref{eq:rankpay} at the maximum gives
\[
 0=\int_0^1P_*(t)\varphi(t)\,[q(r_*(t))-w(t)]\,dt,\qquad
 w(t)=\frac{\int_t^1P_*(v)[h+\int_0^{r_*(v)}q(z)dz]\,dv}{P_*(t)} .
\]
On the support of $\varphi$ the ranks stay in a compact subinterval of
$(0,\infty)$, where $q$ is bounded. The strictly increasing $r_*$ reaches the
countably many discontinuities of $q$ at only countably many times, so
dominated convergence justifies differentiation.
Thus $q(r_*(t))=w(t)$ almost everywhere. In the coordinate $y$, the
function $\chi(y)=q(-\log y)$ has a continuous version on $(0,1)$ satisfying
\begin{equation}\label{eq:extremalid}
 d(y)\chi(y)=h y+\int_0^y\chi(u)\,du+y\int_y^1\chi(u)\frac{du}{u}.
\end{equation}
Indeed, substitute $t=t(y)$ into $w$, use $P_*(t(y))=b\,d(y)$ and
interchange the two integrals. The right side tends to zero at $y=0$
by dominated convergence and to $h+\int_0^1\chi(u)\,du=1$ at $y=1$.
Thus $\chi(0)=0$ and $\chi(1)=b$. Differentiating the right side once
gives $h+\int_y^1\chi(u)\,du/u$ and twice gives $-\chi(y)/y$. Since
$d''(y)=-1/y$, the equation $(d\chi)''=-\chi/y$ reduces to
$(d^2\chi')'=0$. The endpoint values yield
\[
 \chi(y)=b\,\frac{\int_0^y d(u)^{-2}du}{\int_0^1 d(u)^{-2}du}=x(y).
\]
Monotonicity then gives $q(t)=x(e^{-t})$ for all $t>0$. Normalization
gives $h=1-\int_0^1 x(y)\,dy=Ab$ as in Section~\ref{sec:stationary}.
Substitution in \eqref{eq:ranktransform} and integration by parts give
\[
 P_\lambda(s)=sAb+s\int_0^1 x(y)y^{s-1}\,dy
             =sAb+\int_0^1(1-y^s)x'(y)\,dy=p_s .
\]
This determines $\lambda$ uniquely, since $K_1=1$ and
$K_{j+1}(u)-K_j(u)=u^j$ for $j\ge1$ determine all polynomial moments.
Every subsequential limit is therefore the same $\lambda_\star$.
Joint continuity of $K_s(u)$ on compact subsets of
$(0,\infty)\times[0,1]$ gives locally uniform convergence of the profiles,
also with $s$ replaced by $\lfloor sn\rfloor/n$.
\end{proof}

\subsection{Recovery on nearly extremal reports}

Fix $C>0$ and $m=\lfloor C\sqrt n\rfloor$. Theorem~\ref{th:main} rules
out uniform recovery from the first $m$ reports, even with $\mu_n$.
For any report vector admitting a nearly extremal law, the conclusion
changes.

\begin{proposition}[Nearly extremal reports]\label{prop:critical}
Fix a sequence of exact reports at horizons $1,\ldots,m$ and let
$\mathcal F_n$ be the laws compatible with the $n$th vector. Suppose
some $F_n\in\mathcal F_n$ satisfy $V_n(F_n)/\mu_n(F_n)\to\Gamma_\star$.
The thresholds \eqref{eq:rule} based on these reports alone satisfy
\[
 \sup_{F\in\mathcal F_n}
 \frac{V_n(F)-\mathbb E_F X_{\tau_A}}{\mu_n(F)}\longrightarrow0 .
\]
\end{proposition}

\begin{proof}
Use units in which $\mu_n(F_n)=1$, and write $\Lambda_n$ for the
correspondingly scaled set of compatible measures. For fixed $s>0$ the
reported fractions eventually all lie below $s$. Their product in
\eqref{eq:product} is then at most $\exp[-m(m+1)/(ns)]$. For any
$\lambda_n'\in\Lambda_n$, set $M_n=\max(1,\|\lambda_n'\|)$. We obtain
\begin{equation}\label{eq:flat}
 |P_{\lambda_{F_n}}(s)-P_{\lambda_n'}(s)|
 \le 8M_n(1+s)\exp[-m(m+1)/(ns)] .
\end{equation}
Choose $s\in(0,1)$ so small that $8(1+s)e^{-C^2/s}<s/2$.
Since $s\|\lambda_n'\|\le P_{\lambda_n'}(s)$ and
$P_{\lambda_{F_n}}(s)\le1$, we have $M_n\le2/s$ for all large $n$.
This bounds the masses without using a full-horizon report.

Take any weakly convergent subsequence $\lambda_n'\Rightarrow\lambda'$.
By Proposition~\ref{prop:profile} and \eqref{eq:flat},
$P_{\lambda'}(s)-P_{\lambda_\star}(s)=O(e^{-C^2/s})$ as $s\downarrow0$.
For $\lambda=\lambda_\star,\lambda'$ put
$\sigma_\lambda(dt)=h_\lambda\delta_0(dt)+q_\lambda(t)\,dt$.
By \eqref{eq:ranktransform} their Laplace transforms differ by
$O(s^{-1}e^{-C^2/s})$. Since $d\ge D>0$, we have
$q_{\lambda_\star}(t)=x(e^{-t})=O(e^{-t})$, so $\sigma_{\lambda_\star}$
has a finite exponential moment. Monotone convergence at zero gives
$\sigma_{\lambda'}$ the same finite total mass.

For each $k\ge1$, integrate $[(1-e^{-st})/s]^k$ against the two measures.
Expanding the power gives a difference tending to zero, by the transform
bound at $0,s,\ldots,ks$. Monotone convergence gives identical moments of
every order. The exponential series gives the same finite exponential
moment for $\sigma_{\lambda'}$. Their Laplace transforms agree by their
Taylor series at zero and analytic continuation. Equality of the profiles
at the positive integers now gives $\lambda'=\lambda_\star$.

Thus every sequence from $\Lambda_n$ converges weakly to $\lambda_\star$.
In particular its masses converge uniformly to one and
$\Delta_r(\Lambda_n)\to0$ for every fixed $r$. Rescaling by the
full-horizon mean of any compatible law divides the diameter by a factor
tending uniformly to one. Apply Lemma~\ref{lem:recovery} in those units
and let $r\to\infty$.
\end{proof}

A sequence of report vectors that forces a fixed gap below $\Gamma_\star$ must
therefore have its smallest compatible informed ratio bounded away from
$\Gamma_\star$. Otherwise, along a subsequence one could choose a compatible
law within $1/n$ of the infimum and apply Proposition~\ref{prop:critical}.
Theorem~\ref{th:shortprophet} gives such a gap for sufficiently small $C$.
At $C=1$ the short fractions sum to $1/2+o(1)$.

\paragraph{Open question.}
Given $\mu_n$ and the first $\lfloor\sqrt n\rfloor$ expected maxima, can the
gambler guarantee a $(\Gamma_\star-o(1))$ share of the prophet's reward
uniformly over offer laws?

\appendix

\section{Bounds conditional on the half-horizon mean}\label{sec:endpoints}

Normalize $\mu_{2m}=1$ and write $\rho=\mu_m$. The two half-maxima $B,B'$ are
independent with mean $\rho$, and $\mathbb E\max(B,B')=1$. Hence
\begin{equation}\label{eq:halves}
\mathbb E\min(B,B')=2\rho-1,\qquad
\mathbb E(B'-B)_+=1-\rho.
\end{equation}

\begin{athm}[Conditional guarantee]\label{th:endpointbound}
Put $q_m=(1-1/m)^{2m}$. For every $m$, a rule using the two means earns at least
\begin{equation}\label{eq:endpointbound}
\max\left\{0.7419,\ (1-\sqrt{2\rho-1})^2,\
 \rho-\rho^{q_m}(1-\rho)^{1-q_m}\right\}.
\end{equation}
In particular the conditional guarantee tends to one as $\rho\downarrow1/2$
or $\rho\uparrow1$, uniformly in $m$.
\end{athm}

\begin{proof}
For the second bound take the first offer strictly above one. Write
$M=M_{2m}$ and $q=\mathbb P(M>1)$. Each offer is reached with probability at
least $1-q$, independently of its value. The expected excess above one on
acceptance, counted as zero on failure, is at least
\[
 (1-q)\sum_i\mathbb E(X_i-1)_+\ \ge\ (1-q)\mathbb E(M-1)_+ .
\]
The rule therefore earns at least $q+(1-q)\mathbb E(M-1)_+\ge\mathbb E(M-1)_+$,
since $\mathbb EM=1$. Let $p(x)=\mathbb P(B>x)$ and
$w=\int_0^1p(x)^2dx\le2\rho-1$ by \eqref{eq:halves}. Cauchy--Schwarz gives
\[
 \mathbb E(M\wedge1)=\int_0^1[2p(x)-p(x)^2]\,dx
 \le 2\sqrt w-w\le 2\sqrt{2\rho-1}-(2\rho-1).
\]
Since $\mathbb E(M-1)_+=1-\mathbb E(M\wedge1)$, this gives the second term
of \eqref{eq:endpointbound}.

For the third bound take $\rho<1$ and put $\eta=1-\rho$. Assign cost
$Z=(\rho-X)_+$ to an offer $X$. By Jensen's inequality conditional on $B$,
$\mathbb E\min_{i\le m} Z_i=\mathbb E(\rho-B)_+\le\mathbb E(B'-B)_+=\eta$.
Writing $p_Z(z)=\mathbb P(Z>z)$, Hölder's inequality gives, for $w>0$,
\[
 \mathbb E\min(Z,w)=\int_0^w p_Z(z)\,dz
 \le w^{1-1/m}\left(\int_0^\infty p_Z(z)^m\,dz\right)^{1/m}
 \le w^{1-1/m}\eta^{1/m}.
\]
This is the estimate of Li and Wu \cite[Lemma~2.5]{LiWu}. For $m=1$ it
follows from $\mathbb EZ\le\eta$. Put $w_0=\rho$ and
$w_{j+1}=w_j^{1-1/m}\eta^{1/m}$. With $j+1$ offers left, accept if
$Z\le w_j$ and otherwise continue. The last offer is always taken since
$Z\le\rho$. If the expected continuation cost is at most $w_j$, the
expected cost now is at most $\mathbb E\min(Z,w_j)\le w_{j+1}$.
Thus the reward is at least $\rho-w_{2m}$, giving the third term.

At $\rho=1$ the offers are constant. For every $\rho$ the mean-only rule of
Feng et al.\ earns at least $0.7419$ \cite{Feng}. The gambler uses the rule
with the largest bound at the reported $\rho$.
\end{proof}

\subsection{Two offers}\label{sec:twooffers}

\begin{aprop}[Exact conditional value]\label{prop:twooffer}
For $1/2<\rho\le1$, the optimal worst-case ratio with two offers and reports
$(\mu_1,\mu_2)=(\rho,1)$ is
\begin{equation}\label{eq:twooffer}
2\rho-\sqrt{\rho(2\rho-1)} .
\end{equation}
\end{aprop}

\begin{proof}
The first-offer threshold is $\rho$, the mean of the final offer. With
$p(x)=\mathbb P(X>x)$ the optimal reward equals
$\rho+\mathbb E(X-\rho)_+=2\rho-\int_0^\rho p(x)\,dx$. By
\eqref{eq:halves}, $\int_0^\infty p(x)^2\,dx=2\rho-1$. Cauchy--Schwarz gives
\eqref{eq:twooffer} as a lower bound.

For $1/2<\rho<1$ and small $e>0$, take the root $q_e$ of
\[
 q_e^2+e(1-q_e)=\frac{2\rho-1}{\rho}
\]
tending to $\sqrt{(2\rho-1)/\rho}$. Put probabilities $1-q_e,q_e-e,e$ on
$0,\rho,\rho+\rho(1-q_e)/e$. Its tail has integrals $\int p=\rho$ and
$\int p^2=2\rho-1$, giving $\mu_2=1$. The reward $2\rho-\rho q_e$ tends to
\eqref{eq:twooffer}. For $\rho=1$ the constant law attains the bound.
Minimizing over $\rho$ gives $(2+\sqrt 2)/4$ at $\rho=(1+\sqrt2)/4$.
\end{proof}

\begin{acor}[The value of the second mean]\label{cor:second}
With two offers and only $\mu_2$, every randomized rule has worst-case ratio
at most $332/389$. With $(\mu_1,\mu_2)$ the minimax ratio is
$(2+\sqrt2)/4>332/389$.
\end{acor}

\begin{proof}
Let $B_0$ put probabilities $(8,10,1)/19$ on $(0,3/5,2/3)$ and let
$B_1$ be constant at $2/3$. Write $b_i=\mu_1(B_i)$ and $M_i=\mu_2(B_i)$.
Under law $i$, independently replace each draw by the high offer
$H_i=[1-(1-q)^2M_i]/[1-(1-q)^2]$ with probability $q$. For small $q$ the
full mean is one under both laws, and the final offer has mean
$d_i(q)=(1-q)b_i+qH_i\to b_i+(1-M_i)/2$ \cite[Lemma~C.1]{Feng}.

At an opening $2/3$ the gambler must use the same acceptance probability $a$
under both laws. Here $(b_0,M_0)=(20/57,542/1083)$, so
$d_0(q)\to1301/2166\in(3/5,2/3)$, while $d_1(q)\to5/6$. Grant the gambler
the optimal decision at each other opening value. For all small $q$ he
would accept a high offer and pass at $0$ and $3/5$. Let $(p_0,p_1)=(1/19,1)$
be the base probabilities of $2/3$. The reward under law $i$ is at most
$qH_i+(1-q)[d_i(q)+p_i a(2/3-d_i(q))]$. Uniformly for $0\le a\le1$, the
two affine bounds tend to
\[
 \frac{307}{361}+\frac{143}{41154}a,\qquad 1-\frac a6 .
\]
The minimum is maximized at their intersection $a=342/389$, with value
$332/389$. Proposition~\ref{prop:twooffer} gives the two-mean value, and
$2\cdot389^2-550^2=142>0$ gives the strict inequality.
\end{proof}

\subsection{Rates at the endpoints}\label{sec:endpointrate}

\begin{athm}[Endpoint exponents]\label{th:endpointrate}
Let $W(\rho)$ be the best ratio guaranteed over all even horizons and laws
with $\mu_m/\mu_{2m}=\rho$ when the gambler knows $m$ and the two means. Then
\[
 1-W(\rho)=\Theta(\sqrt{2\rho-1})\quad(\rho\downarrow1/2),\qquad
 \lim_{\eta\downarrow0}\frac{\log(1-W(1-\eta))}{\log\eta}=1-e^{-2}.
\]
\end{athm}

\begin{proof}
Put $d=2\rho-1$. The bounds in \eqref{eq:endpointbound} and
\eqref{eq:twooffer} give
\[
 \sqrt{\rho d}-d\le 1-W(\rho)\le 2\sqrt d-d .
\]
At the other endpoint put $\eta=1-\rho$ and $\alpha=1-e^{-2}$. Since
$q_m\le e^{-2}$ and $\eta<\rho$, \eqref{eq:endpointbound} yields
$1-W(1-\eta)\le\eta+\rho^{1-\alpha}\eta^\alpha$.

For a matching exponent use the capped Pareto cost from
Azar and Biran \cite[Lemma~8.2]{AzarBiran}, with the following choice of
parameters. For $m\ge2$ and $0<a<1$, let $Z$ have support $[a,1]$ and tail
$\mathbb P(Z>z)=(a/z)^{1/m}$ for $a\le z<1$. Take $X=1-Z$. The expected
minimum of $m$ costs is $a(1+\log(1/a))$ and that of $2m$ costs is
$2a-a^2$. Thus $\mu_{2m}=(1-a)^2$ and
\[
 \eta=1-\frac{\mu_m}{\mu_{2m}}
 =\frac{a\log(1/a)-a+a^2}{(1-a)^2}\sim a\log(1/a).
\]
The optimal informed cost with $j$ draws left satisfies $v_0=1$ and
$v_{j+1}=\mathbb E\min(Z,v_j)$. For $a\le v\le1$,
\[
 \mathbb E\min(Z,v)=\frac{m a^{1/m}v^{1-1/m}-a}{m-1}
 \ \ge\ a^{1/m}v^{1-1/m}.
\]
Iteration gives $v_{2m}\ge a^{1-q_m}$. The reported ratio is the same at every
$m$, so letting $m\to\infty$ gives
$1-W(1-\eta)\ge(a^\alpha-2a+a^2)/(1-a)^2$.
The continuous function $\eta(a)$ takes every sufficiently small positive
value, with $a\sim\eta/\log(1/\eta)$ near zero. For some $C>0$ we obtain
\[
 C\left(\frac{\eta}{\log(1/\eta)}\right)^\alpha
 \le 1-W(1-\eta)\le\eta+\eta^\alpha .
\]
Taking logarithms gives the claimed exponent.
\end{proof}

\section{Identification under a single crossing}\label{sec:cross}

For the half-maxima $B,B'$, the reports give the mean $\mu_m=\mathbb E B$ and
half the mean absolute difference $\mu_{2m}-\mu_m=\tfrac12\mathbb E|B-B'|$.
These are the first two L-moments of $B$ \cite[Section~2]{Hosking}. Count
crossings of two cdfs $F,G$ by the sign changes of $F-G$ as $x$ increases,
omitting zeros.

\begin{aprop}[Single-crossing candidate families]\label{prop:cross}
Suppose the gambler knows a finite family of offer laws whose cdfs cross
pairwise at most once. At every even horizon the two means
$(\mu_m,\mu_{2m})$ identify the law in the family and hence recover its
informed value. The sharp prophet ratio over all such families and even
horizons is $\Gamma_\star$.

With only $\mu_{2m}$ there are $\varepsilon>0$ and, at each sufficiently
large even horizon, a known pair in this class on which the best randomized
adaptive rule has ratio at most $\Gamma_\star-\varepsilon$ in the worst case.
Allowing two crossings gives a known pair with a uniform positive gap below
$\Gamma_\star$ even with both reports.
\end{aprop}

\begin{proof}
Suppose two distinct candidates have the same reports. Put $U=F^m$, $V=G^m$,
$D=U-V$, and $W=U+V$. The tail formulas give
\[
 \int_0^\infty D(x)\,dx=0,\qquad \int_0^\infty D(x)W(x)\,dx=0 .
\]
The positive and negative parts of $D$ have equal, nonzero integrals. After
interchanging $F,G$ if necessary, every $x$ with $D(x)>0$ precedes every $y$
with $D(y)<0$. Since $U,V$ are nondecreasing, equality $W(x)=W(y)$
would force both to be constant between $x$ and $y$. Hence $W(x)<W(y)$.
Averaging $W$ against the positive and negative parts of $D$ now gives strictly
different averages, contrary to the second integral. Thus the gambler can use
the optimal rule for the identified law. Every law is allowed as a
singleton family. The sharp informed ratios along
even horizons therefore give sharpness for this class \cite{HK,Kertz}.

Take $S=\{1\}$ in the construction of Theorem~\ref{th:macro}. The difference
of the ordinary intensity tails equals $Lk_c$ below $c$ and a constant
multiple of $\psi G$ on the higher interval $I$. It vanishes elsewhere.
The added high offer is the same on both processes. Below that value, the
cdf of the maximum in one interval is $\exp[-(\lambda+r(x))/n]$ for ordinary
tail $r$, so the cdfs cross at most once. The laws are distinct and have the
same full mean, hence cross exactly once. Theorem~\ref{th:macro} gives the
one-mean gap. Their half-horizon means differ by the first part of the proof.
They are the means of the process maxima up to time $1/2$, so their difference
is independent of $m$.

For $S=\{1/2,1\}$ the low tail difference is again positive below $c$, while
on $I$ it has the form $\psi\sqrt G(\alpha+\beta\sqrt G)$, also after the
adjustment in Section~\ref{sec:finite}. Since $G$ is increasing, the expression
changes sign at most once on $I$, giving at most two crossings in all.
The two reported means agree, so the first part forces at least two crossings.
Theorem~\ref{th:macro} gives the gap for this pair.
\end{proof}

\paragraph{Acknowledgment.}
The author used OpenAI's Codex to check steps in the proofs and revise
the manuscript.

\end{document}